\documentclass[12pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[paperwidth=6.35in,paperheight=9.35in,margin=.82in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{array,booktabs,enumitem,microtype,xcolor,fancyhdr}
\definecolor{deep}{RGB}{20,60,81}\definecolor{teal}{RGB}{0,92,100}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=teal,urlcolor=teal,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Isometry of quadratic tuples in characteristic two},pdfauthor={David Ganz (contributor)}}
\allowdisplaybreaks[2]
\setlist{leftmargin=*,topsep=5pt,itemsep=3pt}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\eps}{\varepsilon}\newcommand{\trp}{\mathsf T}

\DeclareMathOperator{\Alt}{Alt}\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Mat}{Mat}\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\rank}{rank}\DeclareMathOperator{\Quad}{Quad}
\newcommand{\pair}[1]{[ #1 ]}
\begin{document}
\thispagestyle{empty}
\noindent{\small\sffamily\bfseries\color{teal} COMPUTATIONAL ALGEBRA / FINITE FIELDS}
\hfill{\footnotesize\sffamily 12 Dec 2026}
\vspace{1.2em}

{\raggedright\fontsize{24}{28}\selectfont\bfseries\color{deep}
Isometry of quadratic tuples in characteristic two\par}
\vspace{.6em}
{\noindent\large\itshape Radical lifting, exact counts and prescribed determinants\par}
\vspace{1em}\noindent Contributed by David Ganz\par
\vspace{1.1em}\hrule\vspace{1em}
\small\noindent{\small\sffamily\bfseries\color{teal} ABSTRACT}\par\smallskip
\noindent
Given two ordered tuples of homogeneous quadratic forms over an explicitly represented finite field of characteristic two, we give a deterministic polynomial-time algorithm that decides simultaneous isometry, constructs a change of variables and counts all such changes. The field degree is part of the input. The forms may be singular and linearly dependent.

The algorithm uses symmetrizations of powers of the Jacobson radical. The first lifting test selects quadratic refinements on certain symplectic factors. A second test takes values in a binary vector space and can be evaluated on the radical alone. Beyond these tests all corrections are linear. The same method applies to diagrams of linear maps, bilinear pairings and quadratic forms.

We give a determinant formula and a polynomial-time algorithm for any fixed number of determinant prescriptions. For an arbitrary number, decision and counting remain polynomial and witness construction is equivalent under deterministic polynomial-time reductions to root extraction with binary exponents. An application to spaces of quadratic forms branches on the polar image or on the annihilator. For quadratic families with freely varying labels, we parameterize comparison by the slice rank of the polar tensor. Applications include exact isomorphism counts for finite 2-groups with central elementary abelian Frattini subgroup.
\normalsize\clearpage\markboth{Guide}{}\section*{Reading guide}
Sections~1--9 solve the ordered comparison problem. The two encodings in Section~2 can be read separately. The one with a twisted adjoint is particularly useful when the variables of a quadratic condition are themselves obtained by a construction on vector spaces. Section~5 identifies the classical groups that occur, and Section~7 shows that every element of the selected groups lifts.

Sections~10 and~11 give two elementary ways to use the ordered algorithm. For the more difficult problem of changing both the variables and the equations, read Sections~\ref{extra}--\ref{rect}. They use additive characters of groups, triangular changes of basis and frequency estimates on tensors. The bound in terms of slice rank uses no input decomposition.

Section~\ref{alternative} begins a second treatment of the algebra. It follows errors through ordinary powers of the radical and explains how an orthogonal condition first appears. Further examples, algorithms and finite verification details close the paper. All references to running time are deterministic unless the text explicitly describes a probability used in an existence proof.
\medskip

{\footnotesize\noindent\textbf{Mathematics Subject Classification.} 11E04, 15A69, 16Z05, 20D15, 68W30.\par\smallskip
\noindent\textbf{Status.} AI-generated research manuscript. The arguments have not been certified by a proof assistant or verified in full by a human. No claim of priority is made.\par}
\clearpage
\markboth{Contents}{}{\linespread{1.02}\small\tableofcontents}
\AddToHook{cmd/section/before}{\clearpage}
\section{The comparison problem}
A quadratic form in characteristic two can be invisible to its polar pairing. For instance $X_1^2$ and zero have the same polarization. Even when the pairing is nonsingular one can encounter two distinct isometry classes over the same field. An algorithm that simply polarizes each entry of a list loses both kinds of information.

Write $k=\F_q$, $q=2^s$. The field is given by an irreducible polynomial over $\F_2$ or by a binary basis and structure constants. The input includes dimensions, matrices and form coefficients in dense encoding. Complexity is measured in bit operations, with the explicit dimensions included. All outputs counting maps are written in binary. A list with no constraints on a large ambient space is understood to specify that space explicitly.

\begin{theorem}\label{main}
Given ordered tuples $F_1,\ldots,F_m$ and $G_1,\ldots,G_m$ in $\Quad(k^n)$, the set
\[
 \mathcal I(F,G)=\{a\in\GL_n(k): G_i(ax)=F_i(x)\ \text{for all }i\}
\]
admits the following deterministic computations in time polynomial in $n,m,s$ for the first two tasks and in the total explicit input length for the third.
\begin{enumerate}
\item Determine its cardinality and, if nonempty, return an element.
\item Describe its determinant set by a coset in $k^\times$ when nonempty. For a specified determinant return the corresponding count and an element if one exists.
\item Impose additional maps, vectors, covectors and pairings as in the diagrams of Section~\ref{diagrams}. The same conclusions apply to the joint comparisons with one prescribed determinant on a distinguished space.
\end{enumerate}
\end{theorem}

By a quadratic form we mean a homogeneous quadratic polynomial. Even over $\F_2$ its values determine its coefficients by testing basis vectors and sums of two basis vectors. We also address affine changes of variables for formal polynomials. In that problem equality as functions need not suffice.

\subsection{Perspective and scope}
The ordered problem is the homogeneous quadratic instance of isomorphism of polynomials with one secret. Early work on the regular case developed the relationship with simultaneous similarity and module computations \cite{bfp}. Ivanyos and Qiao \cite{iq} placed several of the relevant algorithms in the setting of algebras with involution. Their odd-characteristic correction divides an error by two. In the present characteristic the linearized correction can have a large cokernel.

For the precise binary comparison in Theorem~\ref{main}, Grochow, Ivanyos, Qiao and Sun \cite[Theorem 1.3]{giqs} give a decision procedure with bound $2^{O((m+n)^{3/2})}$. Their reduction from spaces to ordered tuples is an important distinction. A basis change on the space spanned by the equations is an additional unknown. We give parameter bounds for this latter task in Section~\ref{spaces}. Sun \cite[Theorem 2.1]{sun} studies alternating tuples over prime-power residue rings. The additive groups and involutions in our proof are over fields. A residue ring of characteristic four would already change the symmetrization calculation.

This paper develops the arguments in the public MathProofs notes \cite{mp,mp2}. We include the lifting proof and its underlying classical group calculations, since reducing to a tuple of bilinear forms is only one step in the argument. Our formulation separates the additive obstruction from determinant conditions. In particular we prove the second-stage image calculation without a presentation of an orthogonal group. The many-determinant result, the examples of the obstruction spaces and the restriction to the annihilator of the square terms provide additional ways to test the method.

\subsection{Road map}
The basic algorithm has five operations.
\begin{enumerate}
\item Turn simultaneous isometry into a unitary isomorphism in a linear category with two objects. Record the number of auxiliary choices above each comparison.
\item Shrink the four morphism spaces at once. Use the resulting endomorphism algebra to produce a reference isomorphism, leaving one congruence equation.
\item Test the congruence on the semisimple quotient and on a quotient of the space of quadratic refinements. Solve an additive equation for the first lift.
\item Evaluate an additive obstruction on a small list of lifts. Correct it using linear algebra over $\F_2$, then lift through the remaining radical powers.
\item Count the exact residual image and the successive kernel quotients. Remove the known auxiliary multiplicities.
\end{enumerate}
Theorem~\ref{liftmain} is the algebraic core. Theorems~\ref{detthm} and~\ref{spacesmain} explain how to extract more than a single isometry from its data. The ordered algorithms use no number-theoretic conjectures, random selection of elements of matrix spaces or enumeration of a varying field. Later parameterized bounds allow explicit powers of the field size.

\section{Encoding comparisons}\label{diagrams}
All vector spaces have specified bases. A linear category below consists of the two objects to be compared, their four finite-dimensional spaces of morphisms and bilinear associative composition with identities. There is a $k$-linear operation $*$ reversing arrows and products, squaring to the identity. An augmentation associates a scalar $\eps(x)$ linearly to each morphism, respects multiplication and identities, and satisfies $\eps(x^*)=\eps(x)$. A desired isomorphism $u$ satisfies
\[
 u^*u=1,\qquad uu^*=1,\qquad\eps(u)=1 .
\]
We use both equations to avoid any assumption about unequal spaces. Bases, composition and the other structure maps are given explicitly or computed by linear algebra. The matrix models below have polynomial dimension even if one uses the multiplication tables in full.

\subsection{A direct comparison with auxiliary matrices}
Represent $F_i(x)=x^\trp B_i x$, $G_i(x)=x^\trp C_i x$, for instance by upper triangular matrices. Put $P_i=B_i+B_i^\trp$ and $P'_i=C_i+C_i^\trp$. A morphism from $F$ to $G$ has components $a,b,T_1,\ldots,T_m$ with
\[
                   bP_i=P'_ia ,
\]
and an independent scalar $\eps$. Compose by multiplying the blocks
\[
             \begin{pmatrix}a&0\\T_i&b\end{pmatrix}
\]
and multiplying the scalars. Include $a,b$ separately when there are no forms. On all four morphism spaces use the formula, with source and target matrices in their respective positions,
\begin{equation}\label{twisted}
 (a,b,T_i,\eps)^*
   =(b^\trp,a^\trp,T_i^\trp+a^\trp C_i+B_i b^\trp,\eps).
\end{equation}
\begin{lemma}\label{encoding}
These rules define the indicated category. Projection to $a$ maps its augmentation-one unitary isomorphisms onto $\mathcal I(F,G)$ with constant fiber size $q^{mn(n+1)/2}$.
\end{lemma}
\begin{proof}
Transpose the polar equation to obtain the condition on the reverse morphism. Applying~\eqref{twisted} twice adds $P'_i a+bP_i$ to $T_i$, hence changes nothing. When composing on the left by $(A,B,U_i)$ with target matrix $H_i$, the bottom-left component after taking adjoints is
\[
 T_i^\trp B^\trp+a^\trp U_i^\trp+a^\trp A^\trp H_i+B_i b^\trp B^\trp.
\]
In the reversed product the two extra terms $a^\trp C_i B^\trp$ cancel. The identity is fixed. The unitary equation is precisely
\[
 b=a^{-\trp},\qquad T_i^\trp a+a^\trp T_i=B_i+a^\trp C_i a .
\]
An alternating matrix here means a symmetric matrix of zero diagonal. These are exactly the matrices $U+U^\trp$ and exactly the matrices with identically vanishing quadratic evaluation. Thus the right side is alternating exactly at a comparison. The polar equation follows from the equality of forms. Use its strict upper triangle for one choice of $a^\trp T_i$, then add arbitrary symmetric matrices. The choices are independent. In these equal dimensions a left inverse of each block is its two-sided inverse.
\end{proof}

\subsection{Several spaces and prescribed data}
A diagram consists of named vector spaces $V_i$, linear arrows $C:V_i\to V_j$, marked bilinear pairings $B:V_i\times V_j\to k$, vectors, covectors and lists of quadratic forms on individual spaces. A comparison is an invertible linear map $a_i:V_i\to V'_i$ for each name. It transports each object in the list at its stated position. Names may coincide at the two ends of a constraint. Reject mismatched dimensions in advance.

For a diagram without quadratics, use maps $a_i$ on the primal spaces and $b_i$ on their duals, and an augmentation. Add the linear equations
\[
\begin{array}{ll}
 a_j C=C'a_i,\quad b_i C^\trp=C'^\trp b_j
   &\text{for a linear arrow},\\
 b_i B=B'a_j,\quad b_j B^\trp=B'^\trp a_i
   &\text{for a pairing}.
\end{array}
\]
For a vector require $a_i v=\eps v'$ and $b_i^\trp v'=\eps v$. For a covector in column notation require $b_i\ell=\eps\ell'$ and $a_i^\trp\ell'=\eps\ell$. Adjunction exchanges the two blocks and transposes, fixing $\eps$. Each constraint is closed under composition and passes to its paired constraint on adjunction. Unitarity means $b_i=a_i^{-\trp}$. This gives one lift per diagram comparison.

For each quadratic form represented by $F$ on $V$, adjoin a separate space $V\oplus V^*$ with projection to $V$ and the bilinear pairing of matrix
\[
                 \begin{pmatrix}F&I\\ I&0\end{pmatrix}.
\]
The projection forces a matrix $\left(\begin{smallmatrix}a&0\\T&d\end{smallmatrix}\right)$ over the already chosen $a$. The cross blocks of the bilinear comparison force $d=a^{-\trp}$. The top-left block gives the equation in Lemma~\ref{encoding}. Thus the joint lift multiplier is
\begin{equation}\label{mult}
                  q^{\sum_i m_i n_i(n_i+1)/2}
\end{equation}
for $m_i$ forms on each space of dimension $n_i$. Constraints on the original named spaces remain unchanged.

\begin{example}[Subspaces and affine substitutions]\label{aff}
To transport a subspace add it as a new space with its inclusion. Its comparison is forced. Quotients work in the same way with a surjection. Specifying a map exactly can be done by marking a basis and its target images. For polynomials of degree at most two, homogenize with a last variable $z$ to degree two and fix the covector $z$. The allowed matrices are exactly $\left(\begin{smallmatrix}a&t\\0&1\end{smallmatrix}\right)$. Substitution at $z=1$ and homogenization are inverse on the formal polynomial spaces under consideration. This handles affine substitutions including their translation parts.
\end{example}

\section{Refinement and a reference isomorphism}\label{refine}
Write $\pair{x}=x+x^*$ for an endomorphism and $\Alt(R)=\pair{R}$ for the image of this operation in an endomorphism algebra $R$. In particular $\Alt(R)$ depends on the current space of allowed witnesses.

\begin{lemma}[Simultaneous refinement]\label{ref}
One can reduce the four morphism spaces, preserving all desired isomorphisms and the category operations, until for every remaining arrow $x:i\to j$,
\begin{equation}\label{stable}
 x^*x-\eps(x)^2 1_i\in\Alt(R_i),\qquad
 xx^*-\eps(x)^2 1_j\in\Alt(R_j),
\end{equation}
where $R_i,R_j$ are the final endomorphism algebras.
\end{lemma}
\begin{proof}
At each round test both equations using the old spaces for their right sides. For $x=\sum \lambda_i x_i$ the mixed terms in $x^*x$ are symmetrizations. Modulo the indicated image the coordinates involve only $\lambda_i^2$. Taking square roots of the coefficients yields linear equations over the perfect field $k$. The same holds for $xx^*$.

The tests are exchanged by adjunction. Identities and every desired isomorphism pass. For a composite $yx$ the first error is
\[
 x^*(y^*y-\eps(y)^2 1)x+
       \eps(y)^2(x^*x-\eps(x)^2 1).
\]
Congruence transports a symmetrization to a symmetrization using the old composition spaces. The second test follows by adjunction. The new spaces still form a category. Each nonfinal round decreases the sum of the dimensions. At stabilization the witnesses defining the images themselves belong to the final spaces.
\end{proof}

Let $R$ be the refined source algebra, $M$ the forward space as a right $R$-module, and $J=\rad R$ the Jacobson radical. We use the following precise algorithmic input on finite-dimensional algebras. From a matrix basis of a unital algebra over $k$ one can compute a basis of $J$ and an explicit quotient map
\begin{equation}\label{wed}
 R\longrightarrow R/J\simeq\prod_i\Mat_{t_i}(E_i)
\end{equation}
with the $E_i$ given as extensions of $k$, in deterministic time polynomial in the matrix dimension, $\log q$ and the characteristic \cite[Theorem 18]{iq}. The last parameter equals two here. For structure constants use the faithful left regular representation. Preimages can be found linearly. We have $J^{\dim R}=0$, since stationary radical powers are zero by Nakayama's lemma. Involution preserves $J$, and $\eps(J)=0$ by nilpotence. We use basic finite-dimensional algebra as in \cite{lam}.

\begin{lemma}\label{gen}
In deterministic polynomial time one can either reject the instance correctly or obtain an invertible forward arrow $Q$ with inverse in the reverse space and $\eps(Q)=1$. In the latter case all desired isomorphisms are $Qb$ for exactly the solutions
\begin{equation}\label{normeq}
   b\in R^\times,\qquad \eps(b)=1,\qquad b^*D b=1,\qquad D=Q^*Q.
\end{equation}
\end{lemma}
\begin{proof}
An actual unitary $u$ would give $M=uR$, freely on one generator. In $M/MJ$ test that the summand for each simple factor in~\eqref{wed}, multiplied on the right by its matrix unit $e_{11}$, has dimension $t_i$ over $E_i$. The factor projection is multiplication by its central idempotent. The field action is through the center. Failure rules out a free generator.

On a passing summand take such a basis $w_1,\ldots,w_{t_i}$ and form $\sum_j w_j e_{1j}$. Multiplying by $e_{j1}$ recovers $w_j$ and the other units then span the entire summand. Lift the sum over all factors to $Q\in M$. We have $M=QR+MJ$, hence $M=QR$ by nilpotence. If there were a unitary $u$, we would have $Q=uc$ with $cR=R$ and so $c$ a unit by finite dimensionality. Thus rejection is justified if the two inverse equations for $Q$ in the reverse space are inconsistent, or if $\eps(Q)=0$. The equations are linear. Rescale to augmentation one. Multiplication by $Q$ identifies $R$ with $M$, and the assertion follows by substitution.
\end{proof}

No step selects a generic linear combination of matrices in the hope that it is invertible. From~\eqref{stable} we have
\begin{equation}\label{axiom}
 D^*=D,\quad D-1\in\Alt(R),\quad
 x^*x-\eps(x)^2 1\in\Alt(R)\quad(x\in R).
\end{equation}

\section{The filtration of symmetrized errors}\label{filtration}
\begin{theorem}[Algebraic lifting theorem]\label{liftmain}
Let $R$ be a finite-dimensional augmented $k$-algebra with an augmentation-preserving linear involution. Let $D\in R^\times$ satisfy~\eqref{axiom}. One can solve~\eqref{normeq} deterministically in polynomial time, compute its number of solutions and compute the order and residual image of the augmentation-one unitary group. The residual image is a computable direct product of classical groups. No relations among the factors remain after the first test.
\end{theorem}
We prove the theorem through Section~\ref{count}. The image description will suffice for determinant computations without constructing generators for every multiplicative group in~\eqref{wed}.

For $J^0=R$ put
\[
 A_i=\pair{J^i},\qquad
 \delta_D(y)=y^*D y-1,\qquad\delta(y)=y^*y-1 .
\]
Each $A_i$ is a vector subspace of $J^i$ stable under congruence by arbitrary elements of $R$. One cannot generally replace $A_i$ by the self-adjoint elements of $J^i$. For example, in a commutative algebra with identity involution all $A_i$ vanish. We will even have to distinguish $A_0\cap J$ from $A_1$. If $\eps(y)=1$, equation~\eqref{axiom} yields $\delta_D(y)\in A_0$. Also
\begin{equation}\label{coc}
 \delta_D(yg)=g^*\delta_D(y)g+\delta(g).
\end{equation}

\begin{lemma}\label{idem}
There are computable orthogonal self-adjoint idempotents $e,f$ with sum $1$, lifting the central identity of the augmentation factor and its complement, and satisfying
\[
      f\in A_0,\qquad eRe=ke+eJe,\qquad eRf+fRe\subset J.
\]
\end{lemma}
\begin{proof}
The augmentation induces projection onto one $k$ factor of~\eqref{wed}. Its central identity $\bar e$ is self-adjoint. Lift $1-\bar e$ to $x$ and start with $u=x^*x$. It is self-adjoint, $\bar u=1-\bar e$ and $u^2-u\in J$. Replacing $u$ by $u^2$ squares the idempotency error. After logarithmically many squarings it vanishes. Take $f$ the result. As $\eps(f)=0$,~\eqref{axiom} gives $f=f^*f\in A_0$. Take $e=1-f$. The remaining properties hold after passing to the quotient.
\end{proof}

\begin{lemma}[Depth estimates]\label{depth}
For $i\ge1$,
\begin{align}
 x\in J^i &\ \Longrightarrow\ x^*x\in A_{2i-2},\label{loss}\\
 x\in fJ^i&\ \Longrightarrow\ x^*x\in A_{2i}.\label{exact}
\end{align}
\end{lemma}
\begin{proof}
For $x=\sum u_jv_j$ with $u_j\in J$, $v_j\in J^{i-1}$, mixed pairs belong to $A_{2i}$. In each diagonal term $v_j^*u_j^*u_jv_j$, the middle product lies in $A_0$ by~\eqref{axiom}. Sandwiching a symmetrization witness puts it in $J^{2i-2}$. For the second bound use $x^*x=x^* f x$ and $f\in A_0$.
\end{proof}

\begin{lemma}[High layers]\label{high}
If $\eps(y)=1$ and $\delta_D(y)\in A_i$ for $i\ge3$, then $y$ can be corrected to a solution by right multiplication by an element of $1+J^i$.
\end{lemma}
\begin{proof}
The residue of $y$ is invertible by the equation there. For $a=\delta_D(y)$ choose $x\in J^i$ linearly with $\pair{x}=a$. Expand
\begin{equation}\label{expansion}
 \delta_D(y(1+x))=a+\pair{x}+x^*x+\pair{a x}+x^*a x.
\end{equation}
The first two terms cancel. The last three lie in $A_{2i-2},A_{2i},A_{3i}$, respectively. All are in $A_{i+1}$. Iterate until $J^i=0$. All corrections are units of augmentation one.
\end{proof}
The estimate $2i-2\ge i+1$ starts precisely at $i=3$. The first two steps are consequently the only ones requiring other ideas.

\section{Choosing the residue and the first lift}\label{first}
In the semisimple quotient first impose
\begin{equation}\label{residual}
 \bar y^*\bar D\bar y=1,\qquad \bar\eps(\bar y)=1.
\end{equation}
The residue of $D$ at the distinguished component is one. Use a block lift $y=e+y_f$ with $y_f\in fRf$. Such a lift is a unit since $\bar y$ is a unit. Now $a=\delta_D(y)\in A_0\cap J$. Every other lift is $y(1+x)$ with $x\in J$. Equation~\eqref{expansion} modulo $A_2$ gives the map
\begin{equation}\label{tau}
 \tau:J/J^2\longrightarrow A_0/A_2,\qquad
 x+J^2\longmapsto \pair{x}+x^*x+A_2 .
\end{equation}
This is $\F_2$-linear. All cross pairs are in $A_2$ and the norm of any element of $J^2$ is in $A_2$ by~\eqref{loss}. The other terms in~\eqref{expansion} belong to $A_2$ because $a\in J$ and $a\in A_0$. For a fixed residue the equation for a correction is therefore $\tau(x)=a+A_2$.

\subsection{Separating the four corners}
Enumerating the solutions to~\eqref{residual} could cost exponentially much. Instead we classify the residues for which~\eqref{tau} succeeds. Consider
\begin{equation}\label{B}
 B=(f A_0 f\cap J)/(f A_1 f),\qquad
 B_0=\{x^*x+f A_1 f:x\in eJf\}\subseteq B .
\end{equation}
The latter set is a $k$-space. Cross pairs belong to $fA_2f$, and every field scalar is a square. It is stable under congruence by $z\in fRf$ since $xz\in eJf$. A basis of $eJf$ supplies spanning images by taking the norms of its elements.
\begin{lemma}\label{corners}
The given residue lifts to error in $A_2$ if and only if both of the following tests hold.
\begin{enumerate}
\item The class of $eDe-e$ modulo $e A_2 e$ belongs to the image of $eJe$ under~\eqref{tau}.
\item The class of $faf$ in $B$ belongs to $B_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Decomposing a witness to a symmetrization into four corners shows that its two diagonal errors and its paired off-diagonal error can be treated separately. The $e$-corner of $a$ is $eDe-e$. The terms of $\tau$ from $eJe$ affect this corner alone. By~\eqref{exact}, the terms from $fJ$ are just symmetrizations modulo $A_2$. Thus $fJf$ supplies $f A_1 f$, and $fJe$ supplies every paired off-diagonal error lying in $J$. Finally $eJf$ gives a paired error and its norm in the $f$-corner. The former can be canceled freely with $fJe$. These four choices exhaust $J$ and add modulo $A_2$, giving necessity and sufficiency.
\end{proof}

\subsection{The surviving diagonal spaces}
Let $S=fRf/fJf$ and put $\Sym(S)=\{s:s^*=s\}$. Define
\begin{equation}\label{diagmap}
 \rho:\Sym(S)/\Alt(S)\longrightarrow B/B_0,\qquad
 s\longmapsto \text{class of }\pair{\widetilde s}
\end{equation}
using any lift in $fRf$. Indeed the image vanishes modulo $J$ and a change of lift changes it by $fA_1f$. If $s=\pair{v}$ one can lift it to $\pair{\widetilde v}$, which is self-adjoint. Surjectivity follows since $fA_0f=\pair{fRf}$. The kernel is stable under congruence by every element of $S$, using a lift and the stability seen above.

In~\eqref{wed} the involution permutes the factors and acts on a fixed factor by
\[
 Z^*=H^{-1}Z^{\sigma\trp}H ,
\]
where $\sigma$ is the action on the center. To see this, cancel the field action and transpose, then align two sets of matrix units. For example a vector in the image of the first new diagonal unit generates the desired basis by the first column of units. This also gives the change matrix algorithmically. The involution implies $H^{\sigma\trp}=cH$ with $c^\sigma c=1$. If $\sigma=1$, then $c=1$. Otherwise scale $H$ to be Hermitian by solving $d=c d^\sigma$ for nonzero $d$ over the fixed field. A nonzero solution exists since $z/z^\sigma$ runs through the norm-one group by cyclicity. Thus no choice of discrete logarithm is needed.

On an exchanged pair of factors every symmetric element is a symmetrization by taking only the first component. On a fixed factor with $\sigma\ne1$, multiply a symmetric element by a central element of relative trace one. This also gives a preimage. On every remaining factor of $S$, $H$ is alternating. Indeed the identity is a symmetrization by Lemma~\ref{idem}, so $H$ is a sum of a matrix and its transpose. On that factor $\Sym(S)/\Alt(S)$ identifies with the diagonal of the symmetric matrix $Hs$. The action on these columns under congruence by $Z$ is $Z^\trp$ with its entries squared, since all mixed terms cancel. A nonzero column can be sent to any column as the field is perfect. Projecting first by central idempotents therefore proves the following statement.
\begin{lemma}\label{survive}
The kernel of~\eqref{diagmap} is a direct sum of whole diagonal spaces of factors. Which factors occur can be determined by linear algebra.
\end{lemma}

Choose $h_D,h\in fRf$ with $\pair{h_D}=fDf$ and $\pair h=f$, using~\eqref{axiom} and Lemma~\ref{idem}. The element
\[
                \bar y_f^*\bar h_D\bar y_f-\bar h
\]
is symmetric by~\eqref{residual}. Its image under $\rho$ is the class of $faf$ modulo $B_0$. On each diagonal space surviving~\eqref{diagmap}, membership in the kernel gives just
\begin{equation}\label{Qcompare}
  Q_D(\bar y_f v)=Q_1(v),\quad
  Q_D(v)=v^\trp H\bar h_D v,\quad Q_1(v)=v^\trp H\bar h v .
\end{equation}
Here each expression is taken on the component in question. Both polar pairings are nonsingular, with matrices $H\bar D$ and $H$. Thus~\eqref{Qcompare} already entails the residual congruence on that factor. A different choice of the two witnesses produces the same test since~\eqref{diagmap} computes exactly the original obstruction.

\begin{proposition}\label{firstprop}
The existence of a lift with error in $A_2$ is decided by the first test of Lemma~\ref{corners} and independent comparisons of four kinds. On a surviving diagonal space use~\eqref{Qcompare}. On the remaining fixed factors use alternating or Hermitian form comparison according to the field involution. On an exchanged pair choose one invertible matrix freely and solve uniquely for the other. In the self case $D=1$ the resulting residual group $L$ is a direct product of orthogonal, symplectic, unitary and general linear groups.
\end{proposition}
\begin{proof}
Only the exchanged case still requires explanation. Write the involution there as $(a,b)^*=(\theta^{-1}(b),\theta(a))$ for an anti-isomorphism $\theta$. The first component of~\eqref{residual} determines $b$ from $a$. The other follows by self-adjointness of the product. For the self case take $h_D=h$. Lemmas~\ref{corners} and~\ref{survive} show that every combination in the indicated product passes, and solving~\eqref{tau} gives an explicit lift.
\end{proof}

\section{Classical calculations over varying finite fields}\label{classical}
Here we give explicit comparisons and orders for Proposition~\ref{firstprop}. Denote the field of a simple component by $E$ and put $Q=|E|$. Dimensions in this section are taken over $E$. All groups in dimension zero have order one. Square roots in finite fields of characteristic two are powers of Frobenius. Absolute trace is the sum of the successive binary Frobenius conjugates. A relative trace or a fixed space of an involution is obtained by linear algebra. These procedures have cost polynomial in the explicit binary dimensions.

\subsection{Three classical factors}
A general linear factor of degree $d$ has order
\[
                        \prod_{j=0}^{d-1}(Q^d-Q^j)
\]
by counting successive independent columns. An alternating nondegenerate form has a symplectic basis. Choose a nonzero vector, then a partner pairing to one, and split off the plane. For dimension $2l$ this counts
\begin{equation}\label{Sp}
                 |\Sp_{2l}(E)|=\prod_{j=1}^{l}(Q^{2j}-1)Q^{2j-1}.
\end{equation}
All such bases are related by a unique isometry.

For a Hermitian space put $Q=t^2$. If every vector of the current basis has zero length, some off-diagonal coefficient is nonzero. Combining the two corresponding vectors using a scalar with prescribed relative trace after multiplication by this coefficient gives a nonzero length. Every nonzero length lies in the fixed field and can be scaled to one by a square root in that field. Splitting its orthogonal complement gives an orthonormal basis. There are $t^{j-1}(t^j-(-1)^j)$ length-one vectors in dimension $j$. Indeed each nonzero norm has $t+1$ preimages in $E$ and zero has one. If $N_{j-1}$ counts vectors of length one, the number of length-one vectors after adding the final coordinate is
\[
  N_j=N_{j-1}+(t+1)(t^{2j-2}-N_{j-1}),\qquad N_0=0 .
\]
Thus the group order in dimension $d$ is $\prod_{j=1}^d N_j$. Mapping bases supplies deterministic isometries throughout.

\subsection{Nonsingular quadratic forms}
Let $P$ have nondegenerate polar form $B_P$. Choose a symplectic basis. In each plane choose a vector of nonzero length, using the sum of the pair if needed. Normalize it to length one and choose a partner pairing to one. The plane now has equation
\[
                     x^2+xy+a y^2 .
\]
Changing the partner by $b$ times the first vector adds $b^2+b$ to $a$. The image of this binary linear map is the absolute-trace kernel by dimension and invariance of trace. Choose one element of trace one by testing a binary basis. Normalize all planes to $a=0$ or to this one element. The first plane is hyperbolic by the variable change $x(x+y)$. The second is the norm plane for $E[z]/(z^2+z+a)$, since the polynomial is irreducible exactly when the trace is one.

Two copies of this norm plane split into a pair of hyperbolic planes. Their diagonal is a totally singular space of half dimension. Take a basis there and choose polar-dual partners. Make the partners mutually perpendicular by adding a suitable multiple of the second basis vector to the first partner, then kill their lengths by adding multiples of their respective dual basis vectors. Thus only the parity of the number of norm planes remains. Call the two types $+$ and $-$ and write $\sigma=1,-1$, respectively.

To distinguish them, for every nontrivial additive character of $E$ the sum of its values on the lengths in a hyperbolic plane is $Q$ by summing the character on $xy$. In a norm plane it is $-Q$ by the norm count above. Multiplication over the planes and additive character orthogonality give the zero count in dimension $2l$ as
\begin{equation}\label{zeros}
                 Z_l^\sigma=Q^{2l-1}+\sigma(Q-1)Q^{l-1}.
\end{equation}
This proves inequivalence and also yields an order calculation. If there is a hyperbolic plane, choose the first nonzero singular vector $v$ in $Z_l^\sigma-1$ ways. Among partners pairing to one exactly one per translate by $Ev$ is singular, giving $Q^{2l-2}$ choices. The orthogonal complement retains the type by the character sum, so multiply by its isometry group order. For the remaining norm plane there are $Q+1$ choices for a unit vector and two for the prescribed partner, since a fixed partner's length equation is $b^2+b=0$. This gives the order recursively, without a group enumeration. A comparison is obtained by performing the same basis construction on the two inputs.

\subsection{Why the quadratic test can survive}
Consider $xy$ and $x^2+xy+y^2$ over $\F_2$. The two polar matrices are equal. Their zero counts are three and one. Passing only the symplectic test would miss the obstruction. To see how a diagonal class actually survives in our algebra, use the direct model for a single nonsingular form in a self comparison. The polar equation determines $b=P aP^{-1}$. Ignoring the scalar factor, the quotient is $\Mat_n(k)$ and the radical consists of the $T$-blocks only, of square zero. The refinement condition on this factor holds whenever its identity is a symmetrization there. In detail, lift a symmetric residue $a$ with $T=0$. Here $F$ denotes a matrix representing the form. The symmetrization has lower block $a^\trp F+F b^\trp$, with $b^\trp=a$ for a symmetric residue. Its diagonal is that of $Pa$, since its $i$th entry is the sum of the two cross terms involving $F$ and $a$. The symmetrizations from the radical have zero diagonal. Conversely every zero-diagonal symmetric lower block is obtained from the radical. For the identity residue the diagonal is zero, which by itself says nothing about lifting a symmetrization \emph{to} the identity.

To check that last lift, represent the form by $F$ and take an endomorphism with first block $a$ satisfying $Pa=F$ (so $a+a^*=1$ on the residue). Then $b^\trp=1+a$ and the lower error for its symmetrization is $a^\trp F+F(1+a)$. This is zero since $a^\trp F=F^\trp a$ and $(F+F^\trp)a=F$. Hence the whole identity of the nonscalar summand is a symmetrization, and so are all its $x^*x$ by congruence. The scalar factor is independent. Refinement leaves this endomorphism algebra unchanged. Here $eJf=0$ and the calculation of the diagonal shows that $\rho$ is injective on the entire factor. For $xy$ over $\F_2$ the resulting group on the primal space has order two, whereas the symplectic group has order six.

\section{A binary obstruction to the second lift}
Define
\[
 \Gamma=\{g\in R^\times:\eps(g)=1,\ \delta(g)\in A_2\},
 \qquad K=\Gamma\cap (1+J).
\]
Congruence by units preserves $A_2$ in both directions. By~\eqref{coc}, $\Gamma$ is a group, and if $y$ is a first lift, the entire set of first lifts is $y\Gamma$. The residue map gives
\[
 1\longrightarrow K\longrightarrow\Gamma\longrightarrow L\longrightarrow1 .
\]
In particular the last arrow is onto by Proposition~\ref{firstprop}. To generate $K$, first lift an $\F_2$-basis of $\ker\tau$ by $x\mapsto1+x$. Include $1+x$ for representatives of binary bases of all $J^i/J^{i+1}$ with $i\ge2$. Indeed $1+J^2\subseteq K$ by~\eqref{loss}. In each layer multiplication adds the leading coefficients. Successively removing those coefficients proves generation.

\subsection{Compression to the augmentation}
Put $W=eA_2e/eA_3e$ and on first lifts define
\[
 \beta_D(y)=e\delta_D(y)e+eA_3e,\qquad\beta=\beta_1 .
\]
\begin{lemma}\label{binary}
For $g\in\Gamma$ one has $\beta_D(yg)=\beta_D(y)+\beta(g)$. Moreover $\beta_D(y)=0$ precisely when $y$ can be corrected to error in $A_3$ by right multiplication by $1+x$ with $x\in fJ^2$.
\end{lemma}
\begin{proof}
We have $ge=e+r$ with $r\in J$. For $a=\delta_D(y)\in A_2$, compression of $g^*ag$ differs from $eae$ by $\pair{e a r}+r^*a r$. The terms belong respectively to $A_3$ and $A_4$, and both have support in the $e$-corner since $re=r$. Apply~\eqref{coc}.

Write $a=\pair v$ with $v\in J^2$. The explicit choice
\[
        x=fvf+fve+fv^*e
\]
satisfies $\pair x=a-eae$. In~\eqref{expansion} all terms after the linear ones belong to $A_4$ by~\eqref{exact} and $a\in A_2$. Hence this correction works when $eae\in eA_3e$. Conversely $e\pair x e=0$ for $x\in fJ^2$, so such a correction leaves the compressed class unchanged.
\end{proof}

Thus $\beta$ is a homomorphism to the additive group of $W$. Set $C=\beta(K)$, found by evaluating the generators just constructed. In general we use the binary span, since the squaring terms need not be $k$-linear. The rule
\begin{equation}\label{phi}
 \phi:L\longrightarrow W/C,\qquad l\longmapsto\beta(g)+C
 \quad (\bar g=l,\ g\in\Gamma)
\end{equation}
is well defined. The lift $g$ is obtained by~\eqref{tau}.

\begin{proposition}\label{resimage}
The exact residual image of $\mathcal U=\{g:\eps(g)=1,\ g^*g=1\}$ is $L_0=\ker\phi$. Given a member of $L_0$ one can lift it to $\mathcal U$ in polynomial time.
\end{proposition}
\begin{proof}
An exact lift has zero error. Conversely take any first lift of a member of the kernel. Its $\beta$-value is in $C$. Express that value as a binary sum on the generators of $K$ and multiply on the right by their indicated product. Lemma~\ref{binary} now applies, followed by Lemma~\ref{high}. All changes preserve the residue.
\end{proof}

\subsection{Which factors have to be evaluated?}
The image in~\eqref{phi} might seem to require generators of all the classical groups. Here the form of the first test sharply limits the calculation.

\begin{lemma}\label{few}
The homomorphism $\phi$ vanishes identically, even when $q=2$.
\end{lemma}
\begin{proof}
In the self comparison take an element supported on one general linear, unitary or orthogonal factor. In the first two cases the symmetric quotient on that support is zero. In the last case the diagonal comparison itself is imposed. With $h_D=h$, the class of $\bar y_f^*\bar h\bar y_f-\bar h$ is consequently zero in $\Sym(S)/\Alt(S)$, before applying $\rho$. It follows that $y_f^*y_f-f\in fA_1f$. Starting from $e+y_f$, solve the first correction with $x\in fJf$ alone by~\eqref{exact}. The corrected map fixes $e$ on both sides, giving $\beta=0$.

For an alternating nonsingular pairing $B$ over $E$, use the transvections
\[
 T_{v,c}(w)=w+cB(w,v)v,\quad v\ne0,\quad c\in E .
\]
They preserve $B$ by expansion. We recall why they generate. If $B(u,w)\ne0$, use direction $u+w$ and coefficient $1/B(u,w)$ to send $u$ to $w$. Two nonzero orthogonal vectors can first be connected through a vector pairing nontrivially with both, since two proper hyperplanes do not cover the space. Thus we may match the first vector $u$ of a symplectic pair. To match partners $v,w$ with $B(u,v)=B(u,w)=1$, the same direction $v+w$ fixes $u$. If $B(v,w)=0$, use the intermediate partner $v+u$, which pairs to one with each. Continue on the orthogonal complement.

Scaling the direction scales the parameter by a square. By transitivity and perfectness all nonidentity transvections are conjugate, so their images in an abelian group coincide. One can already conclude when $|E|>2$ by adding two distinct nonzero parameters. There is a uniform argument, from \cite{mp3}, which also covers $\F_2$.

Even if the factor imposes no quadratic test, take the particular refinement $Q_1$ of~\eqref{Qcompare} given by our chosen $h$. Its polar is $B$. Any symplectic isometry preserving this refinement has a lift fixing $e$ on both sides by the same calculation as for an orthogonal factor. Choose $v$ with $Q_1(v)=1$. Such a vector exists since the polarization is nonzero, and we can rescale a nonzero value. Then $T_{v,1}$ preserves $Q_1$, since the change of value on $w$ is
\[
         B(w,v)^2 Q_1(v)+ B(w,v)^2=0.
\]
The transvection class therefore has zero image, and generation proves the lemma.
\end{proof}

This step uses the existence of one lift of one transvection in the kernel of the additive map. It does not assert that all symplectic transformations preserve the chosen refinement. For $xy$ over $\F_2$, for instance, the symplectic group acts transitively on the three nonzero vectors whereas just one has value one.
\begin{corollary}\label{dec}
For a first lift $y$, the norm equation is soluble precisely when $\beta_D(y)$ lies in the binary span of the computed values on the generators of $K$ alone.
\end{corollary}
\begin{proof}
By the lemma the span equals $\beta(\Gamma)$. Necessity follows from the coset $y\Gamma$. For sufficiency solve a binary system, multiply $y$ by the selected elements and apply the two correction lemmas. The lifted elements need not commute. Only their images under $\beta$ are added.
\end{proof}

\section{Counting and recovering all radical layers}\label{count}
Let $K_i=\mathcal U\cap(1+J^i)$ for $i\ge1$. The map $g\mapsto g-1+J^{i+1}$ embeds $K_i/K_{i+1}$ in the additive group of $J^i/J^{i+1}$. Denote its image by $P_i$.

For $i=1$ form the binary linear span $H$ of the pairs
\[
       (g-1+J^2,\beta(g)),\qquad g\text{ a chosen generator of }K .
\]
Both components are homomorphisms, so $H$ is the full joint image. Then
\[
       P_1=\{u:(u,0)\in H\}.
\]
One inclusion follows by exactness. For the other, realize the pair by a product of generators. Lemmas~\ref{binary} and~\ref{high} correct it without changing the first component. Projecting away the second component before taking this intersection could overcount.

For $i\ge2$ take the kernel
\[
 P_i=\ker\left(J^i/J^{i+1}\longrightarrow A_i/A_{i+1},
         \quad x\longmapsto\pair x+x^*x\right).
\]
This is a binary linear map by~\eqref{loss}. Cross pairs belong to $A_{2i}$ and the norm of a change of representative lies in $A_{2i}$. A representative of a kernel element gives a unit $1+x$ with error in $A_{i+1}$ and hence an exact lift by Lemma~\ref{high}. Necessity is immediate by reduction.

\begin{proof}[Conclusion of Theorem~\ref{liftmain}]
If the first comparison fails, or Corollary~\ref{dec} fails, return zero for the given equation. To compute the group order and image even on failure, apply the procedure separately to $D=1$, where the identity ensures success. Otherwise the algorithm has produced one solution. All solutions form a right torsor for $\mathcal U$, so their number is
\begin{equation}\label{unitorder}
 |\mathcal U|=|L|
                 \prod_{i\ge1}2^{\dim_{\F_2}P_i}.
\end{equation}
The classical calculations give $|L|$ and Lemma~\ref{few} identifies $L=L_0$. The above lifts of bases also give generators for $K_1$ by successive elimination. Every step uses polynomial-dimensional spaces, at most $\dim R$ layers and field operations with polynomial bit cost. Products of generator lifts require only a binary choice for each vector used in a linear system. The order is at most $q^{\dim R}$. This proves all assertions.
\end{proof}

\begin{proof}[Unrestricted part of Theorem~\ref{main}]
Apply Lemmas~\ref{ref} and~\ref{gen}, solve the norm equation and multiply the solution on the left by $Q$. Read off the original maps and divide~\eqref{unitorder} by the common multiplicity~\eqref{mult}. The auxiliary spaces have dimension polynomial in the input and all initial arrow conditions are linear. This proves the decision, construction and unrestricted counting assertions.
\end{proof}

\begin{example}[A trace obstruction in a local algebra]
Let $R=k[t]/(t^3)$ with augmentation at zero and $t^*=t+t^2$. Substitution twice gives $t$ and $A_0=A_1=kt^2$, $A_2=0$. The norm of $a+bt+ct^2$ is $a^2+(ab+b^2)t^2$, giving~\eqref{axiom} for $D=1+\lambda t^2$. The residual comparison always passes. The remaining equation for $1+ut+vt^2$ is
\[
                u^2+u=\lambda .
\]
There are $2q$ solutions for absolute trace zero and none otherwise. This is already a failure of lifting over the smallest field for $\lambda=1$. It also illustrates why the prime field in the kernel computation matters.
\end{example}

\section{Several determinant conditions}\label{detthmsec}
A comparison can have prescribed determinants on several named spaces, including spaces added to express subspace or quotient constraints. Let $h$ be the number of prescriptions, in the given bases over $k$. We use the following search problem for comparison. Given $d\ge1$ in binary and $a\in k^\times$, find $z\in k^\times$ with $z^d=a$ or report failure.
\begin{theorem}\label{detthm}
For arbitrary $h$, joint determinant feasibility and the exact number of comparisons are computable in deterministic polynomial time. The attainable tuples, if nonempty, have a polynomial-size coset description. For fixed $h$ construction is also polynomial. For varying $h$ the construction problem and the root search problem reduce to one another by deterministic polynomial-time oracle reductions. The reduction from root extraction already uses diagrams of linear maps with vertex dimensions at most three and identical source and target.
\end{theorem}

\subsection{Which components contribute?}
Suppose a first exact comparison has determinant vector $t_0$. It suffices to compute the determinant image on the self group $\mathcal U$. For each named primal space $M_j$, projection to the corresponding matrix block makes it a unital left $R$-module. The filtration $J^iM_j$ is invariant, with successive quotients modules for $R/J$. Let $m_{ji}$ be the total multiplicity of the natural column module for $\Mat_{t_i}(E_i)$ over all those quotients. To compute it, apply the corresponding diagonal matrix unit $e_{11}$ on each quotient, take the dimension over $E_i$ and sum. Representatives of the matrix unit suffice. For a unit with residue $(g_i)$,
\begin{equation}\label{module}
       \det_k(g\mid M_j)=
         \prod_i N_{E_i/k}(\det_{E_i} g_i)^{m_{ji}}.
\end{equation}
This follows by block triangularization along the filtration. For the field restriction identity, extend scalars to a splitting field. A finite field extension separates into one copy for each embedding, so the determinant is the product of the conjugates.

At the augmentation the determinant is one. At any fixed factor, the determinant of the adjoint differs from the original determinant by a field automorphism fixing $k$. Thus the norm in~\eqref{module} equals its inverse and is one, as $q-1$ is odd. At an exchanged pair $(i,i')$ the two norms are reciprocal by the same argument with the field identification. The first norm takes every value in $k^\times$ independently. Indeed each entire general linear factor lies in $L_0$ by the proof of Lemma~\ref{few}, and finite-field norms are onto.

Index the $b$ exchanged pairs in a fixed orientation. Define $M$ to be the integer matrix with columns $m_{\bullet i}-m_{\bullet i'}$ for these pairs, restricted to the $h$ specified vertices. For an integer matrix $A$ write
\[
    [A]_\times(z)_j=\prod_i z_i^{A_{ji}},\qquad
        [AB]_\times=[A]_\times\circ[B]_\times .
\]
The determinant set is precisely
\[
              t_0 [M]_\times((k^\times)^b).
\]
The multiplicity~\eqref{mult} is unchanged by prescriptions on original vertices. Since each nonempty fiber of a homomorphism has size equal to that of the kernel, divide the unrestricted comparison count by the cardinality of this image to get the count for each attained tuple.

\subsection{The integer calculation}
Compute a Smith normal form $UMV=\Delta$ with unimodular transformations using the polynomial bit algorithm of Kannan and Bachem~\cite{kb}. Put $m=q-1$, take the nonzero diagonal entries $d_1,\ldots,d_t>0$ and let $c_i=\gcd(m,d_i)$. Reject a prescribed tuple with a zero coordinate. For any remaining tuple $t_*$ put $a=[U]_\times(t_*/t_0)$, with coordinatewise division. Cyclicity gives the feasibility tests
\[
         a_i^{m/c_i}=1\quad(i\le t),\qquad
         a_i=1\quad(t<i\le h).
\]
The cardinality used above is $\prod_{i=1}^t m/c_i$. These formulas include an empty matrix or a trivial multiplicative group. They require no factorization of $m$. Given solutions of $z_i^{d_i}=a_i$ for $i\le t$, complete the vector of length $b$ with ones and apply $[V]_\times$ to obtain the desired first norms.

When $h$ is fixed, each $d_i$ is at most $h!N^h$ where $N\ge1$ bounds the explicit vertex dimensions. Indeed their product divides every nonzero maximal rank minor, and the entries of $M$ are bounded by $N$. Thus one only needs polynomial degree root finding in this case. For later use, over any explicit binary field $E$ and polynomial $P$ of polynomial degree compute
\[
             \gcd(P,X^{|E|}-X)
\]
by modular powering. The result splits with distinct roots. For a binary basis $b_i$ of $E$ take successive gcds with $\Tr_{E/\F_2}(b_iX)$ and its translate by one, computing trace polynomials modulo the current factor. The trace pairing separates any two distinct roots. Thus the resulting factors are linear, at polynomial bit cost.

\subsection{Lifting an arbitrary norm}
We include the norm inversion argument of~\cite{mp2} because surjectivity alone need not exhibit an element. Let $[E:k]=d$ and $y\in k^\times$. Factor $d$ by trial division, which is polynomial in the explicit dimension. Split $m$ into its prime power parts for primes $\ell$ dividing $d$ and the remaining coprime part $m_0$. Project $y$ to each part by a power equal to one modulo that part and zero modulo the other parts. Ignore parts of size one. On the remaining component use the base-field element $y_0^{d^{-1}\bmod m_0}$, whose norm is $y_0$.

For each extracted $\ell$ let $u=v_\ell(|E|-1)$ and $v=v_\ell(m)$. Find a nontrivial $\ell$th root of unity in $E$, then extract $\ell$th roots repeatedly up to order $\ell^u$. In the cyclic group each such step exists and increases the order by a factor $\ell$. All polynomials have degree at most $d$. The resulting element $z$ has norm $w$ of order $\ell^v$, since the norm exponent is $(|E|-1)/m$. Write the desired component as $w^a$. Recover the digits of $a$ from low to high. After removing the first $j$ digits, raise the remaining element to $\ell^{v-j-1}$ and compare against the $\ell$ powers of $w^{\ell^{v-1}}$. The matching exponent is the next digit. Use $z^a$ as the preimage of this component. Multiply the resulting preimages.

For each desired first norm insert its preimage into one diagonal position of the first matrix of the pair, setting all remaining diagonal positions to one. The paired matrix is forced. Set other factors to the identity. Proposition~\ref{resimage} lifts this residue, and right composition with it gives the required comparison. This proves all upper bounds in Theorem~\ref{detthm} and completes Theorem~\ref{main}.

\subsection{Encoding a binary exponent with small vertices}
To prove the reverse reduction introduce a one-dimensional vertex carrying an unknown scalar $x\in k^\times$. A direct sum vertex with its ordered input inclusions has comparison matrix diagonal in the given basis, with the listed scalars on its diagonal. Two inclusions from the same vertex into different coordinate lines are allowed. Give a two-input vertex determinant one to require inverse scalars. To impose a multiplication $z=xy$, introduce the inverse scalar $z'$ by this rule and give the sum of $x,y,z'$ determinant one. Every auxiliary comparison is now forced given the inputs.

Use repeated squaring and multiplication according to the binary expansion of $d$, and prescribe determinant $a$ on the output line. For $d=1$ use the input line itself. The diagrams have size polynomial in $\log(1+d)$ and the field encoding, even with dense zero blocks. Reading the first scalar of any witness solves the root problem. Conversely any root extends uniquely to a comparison. This proves Theorem~\ref{detthm}. It gives no lower bound against polynomial-time root extraction.

\begin{example}[Coincident summands]
Use one line with comparison $x$ and three coordinate inclusions from this line into a three-space. Over $\F_{16}$ the attainable determinants on the three-space form the subgroup of order five, and every attained determinant occurs three times. Replacing three by two makes the map bijective. This illustrates the need for the multiplicities in~\eqref{module} even in an algebra with no complicated radical.
\end{example}

\section{When the output coordinates may change}\label{spaces}
Let $V,V'$ be $n$-spaces. We now ask for all $g:V\to V'$ invertible with $g^*U'=U$ for given $m$-dimensional subspaces of homogeneous quadratics, where $g^*$ here denotes polynomial pullback. Write $p$ for polarization, put $r=\dim p(U)$ and let $h=\binom{n+1}{2}-m$. Reject mismatched dimensions or polar ranks. The rank $r$ is a dimension in the space of forms, unrelated to the maximum rank of an individual polar matrix.

\begin{theorem}\label{spacesmain}
The comparison count and one witness when possible, also with prescribed determinant on $V$, can be computed in deterministic time
\[
           q^{\min(r^2,h^2)}\operatorname{poly}(N),
\]
where $N$ denotes explicit binary input length. An ordered parameterization with a freely varying invertible map between the label spaces can be treated within the same bound using its image for $U$.
\end{theorem}

\subsection{Recovering the forms from polar data}
The kernel of $p$ consists of the squares of linear forms. Put
\[
 L=\{\ell\in V^*:\ell^2\in U\},\qquad T=L^\perp\subset V.
\]
Compute $L$ by taking square roots of the diagonal coefficients of a basis of the polar kernel in $U$. Perfectness gives $\dim L=m-r$. For each $b\in p(U)$ choose a representative $F_b\in U$ with polar $b$. The restriction to $T$ is independent of the choice. In particular
\[
      R_U:p(U)\longrightarrow\Quad(T),\qquad b\mapsto F_b|_T
\]
is linear. The exact reconstruction identity is
\begin{equation}\label{recon}
 U=\{F:p(F)\in p(U),\ F|_T=R_U(p(F))\}.
\end{equation}
Indeed the difference between such an $F$ and a representative is a square $\ell^2$ vanishing on $T$, hence $\ell\in L$. This argument works also for $T=0$ or $p(U)=0$. One needs the full ambient polar form in this test. Restriction alone could lose mixed terms between a complement and $T$.

Enumerate the linear isomorphisms $\lambda:p(U)\to p(U')$ in at most $q^{r^2}$ trials. For each, build a diagram with the inclusion $T\to V$, the ordered bilinear pairings of a basis $b_i$ of $p(U)$ on $V$, and the ordered quadratic forms $R_U(b_i)$ on $T$. Use the corresponding primed data for $\lambda b_i$. A diagram comparison is precisely a $g$ carrying $T$ onto $T'$ and matching these pairings and restrictions. Its map on $T$ is forced. By~\eqref{recon} it carries the whole space of forms. Conversely every $g$ carrying the space determines the branch uniquely by inverse pullback on the polar image. Sum the counts, retaining one witness from any nonempty branch. Theorem~\ref{main} applies with the determinant on $V$ if requested.

\begin{example}
On a three-space with coordinates $x,y,z$ take $U=\langle x^2,xy+z^2\rangle$ and $\widetilde U=\langle x^2,xy\rangle$. The square spaces and polar images coincide. On $T=\{x=0\}$ the restriction maps differ, one of rank one and one of rank zero. Thus no variable change identifies the spaces. Adding any multiple of $x^2$ to either representative has no effect.
\end{example}

\subsection{A second branch bound by duality}
There is a natural identification
\[
 \Quad(V)^*=(V\otimes V)^{\mathrm{swap}}
       =\{\text{symmetric bilinear forms on }V^*\}.
\]
Indeed $\Quad(V)$ is the quotient of $V^*\otimes V^*$ by the span of the differences under interchange. Taking the dual gives the fixed subspace, even in characteristic two. No averaging operator is used. Consequently $U^\perp$ in this dual space is an $h$-space of symmetric bilinear forms. The map $g^{-\trp}:V^*\to V'^*$ transports the annihilators exactly when $g$ transports the original spaces, by double annihilation. Enumerate the label changes on bases of the annihilators in at most $q^{h^2}$ trials. In each trial the ordered bilinear comparison is polynomial and a determinant prescription is inverted. Each comparison specifies just one label change, so the counts add. Use whichever branch bound is smaller.

\subsection{Dependent equations}
Given a linear parameterization $F:X\to U$ onto its image, let $\dim X=l$ and use equally many primed parameters. For a successful $g$ the required $f:X\to X'$ satisfies $g^*F'(fx)=F(x)$. On the quotients by the kernels this determines an invertible map uniquely. In bases adapted to the kernels, the map on the kernels is arbitrary invertible, the block from a complement to the target kernel is arbitrary and the other off-diagonal block is zero. Thus the extra count is
\[
                  q^{m(l-m)}|\GL_{l-m}(k)|.
\]
Choosing bases also gives a witness. This completes Theorem~\ref{spacesmain}. The determinant provision there concerns the variable map. When $l>m$ a specified label determinant would divide the extra count by $q-1$ since it can be supplied by one scaling on the kernel.

\section{Groups and tensors}
\subsection{A count for central elementary abelian Frattini subgroups}
Suppose $G$ is a finite $2$-group given by its table, with central elementary abelian Frattini subgroup $P=G^2[G,G]$. Put
\[
 \begin{gathered}V=G/P,\quad n=\dim V,\quad m=\dim P,\\
 r=\dim [G,G],\quad h=\tbinom{n+1}{2}-m .\end{gathered}
\]
Dimensions here are binary. Centrality and exponent two make the map
\[
                Q:V\longrightarrow P,\qquad xP\longmapsto x^2
\]
well defined. Its polar pairing is the commutator, bilinear by centrality. Expansion using lifts of an ordered basis expresses $Q$ as a sum of square terms with coefficients the generator squares and cross terms with coefficients the pairwise commutators. In particular $Q$ is a vector of homogeneous quadratics, with square terms representing linear functions on binary points.

The values span $P$, since every commutator is a sum of such values. Hence $P^*\to\Quad(V)$ is injective and the image $U$ has dimension $m$. The polar map on the image has rank $r$ by duality. For any $g:V\to V'$ comparing the spaces there is exactly one invertible $b:P\to P'$ with $Q'(gv)=bQ(v)$, obtained by dualizing the induced change of labels.
\begin{corollary}
For two such tables the number of group isomorphisms and one isomorphism when possible are computable in
\[
              2^{\min(r^2,h^2)}\operatorname{poly}(\text{table size})
\]
time after rejecting unequal parameter lists. The count equals the quadratic-space count times $2^{mn}$.
\end{corollary}
\begin{proof}
A group isomorphism preserves $P$ and induces the indicated pair. Conversely for every pair choose arbitrary lifts of the images of the ordered basis of $V$. Each element has a unique expression as an ordered product of the basis lifts with binary exponents, followed by an element of $P$. Map these expressions using the chosen lifts and $b$. Reordering factors during multiplication inserts commutators, and removing repeated factors inserts squares. Both insertions are respected by the comparison and all inserted elements are central. The resulting bijection is a homomorphism. The $2^{mn}$ independent choices give distinct maps. All subgroup generation, basis selection and normal form calculations are polynomial in the table size, so Theorem~\ref{spacesmain} gives the assertion.
\end{proof}
For instance the dihedral and quaternion groups of order eight give the two plane types in Section~\ref{classical}. Two generating reflections in the first have square one in group notation and nontrivial commutator. In the second all noncentral elements have nontrivial square. The variable isometry orders are two and six. The common multiplier is four, giving automorphism group orders eight and twenty-four.

The estimate above is useful for small commutator dimension or small codimension. It is not a uniform improvement in all ranges on the methods of~\cite{giqs} or the tensor reductions in~\cite{mp2}. For $m$ close to $\binom{n+1}{2}$ the dual calculation can entirely avoid a search in the large space $P$.

\subsection{Bilinear maps with marked output data}
Suppose a bilinear map $A:V\times W\to Z$ has a prescribed output comparison $b:Z\to Z'$. Choosing a basis of $Z'^*$ reduces $A'(gv,hw)=bA(v,w)$ to ordered pairings, one per basis covector. Thus even for distinct input spaces we can impose simultaneous determinant restrictions on $g,h$, add linear intertwiners between them or identify the two inputs. With a free output of dimension $d$ one may instead branch over $\GL_d(k)$. Counts from the branches count triples, including $b$. For maps with a common input, recording $A(v,v)$ alone could lose the alternating part of $A$. The bilinear diagram keeps this part, and a simultaneous quadratic condition can still be imposed separately. This is one reason for developing both diagram constructions.

If all three spaces are free to change basis, any tensor mode may serve as the output after dualizing and permuting modes. One therefore obtains a bound $q^{d^2}\operatorname{poly}(N)$ with $d$ the smallest mode. A dualized determinant is inverted. This use of one small mode is elementary. The more demanding case in which every mode is large motivates the different slice parameters studied in~\cite{mp2}.

\section{Characters of groups of comparisons}\label{extra}
In the remaining algorithms we compare maps that are already solutions to many equations. One last family of equations takes values in an additive group. To see the distinction, suppose $C$ is a nonempty set of comparisons, $G$ its source automorphism group and $\Delta:C\to D$ a function to an explicitly represented binary vector space. Suppose
\begin{equation}\label{disp}
 \Delta(cu)=\Delta(c)+\partial(u)\qquad(c\in C,\ u\in G)
\end{equation}
for a function $\partial$ independent of $c$. Then $\partial$ is a homomorphism. Having found one $c$, we can decide whether zero is attained as soon as we know the image of $\partial$. If $d$ is its binary dimension the number of comparisons with zero displacement is either zero or $|G|/2^d$. Finding the required correction only needs elements of $G$ giving spanning values. Generating $G$ can be a much harder algorithmic request.

We say that a list in $G$ detects binary characters if its image spans the image of every homomorphism to an elementary abelian two-group. Equivalently its classes span
\[
                    G/(G^2[G,G]).
\]
The list need not be independent. Detection will be useful when a displacement is only defined after imposing some of the equations.

\begin{lemma}[Passage through a kernel]\label{pass}
Let $\pi:G\to H$ be an epimorphism of finite groups. The union of a list detecting binary characters of $\ker\pi$ and arbitrary lifts of such a list for $H$ detects binary characters of $G$. The image of a detecting list under any epimorphism is detecting.
\end{lemma}
\begin{proof}
For a homomorphism $f:G\to D$ quotient its target by $f(\ker\pi)$. The induced homomorphism factors through $H$. The kernel list accounts for everything lost in the quotient. The second assertion follows by composition.
\end{proof}

This argument also works for a chain of two or three epimorphisms. It does not require homomorphic sections. In particular the lifting algorithm of Section~\ref{count} may make unrelated choices for different elements.

\subsection{Linear and symplectic factors}
In $\GL_d(E)$ the diagonal scalings have odd order. Elementary additions and such scalings generate the full group by row reduction, since in characteristic two a swap is a product of three additions. The nonidentity elementary additions are conjugate by diagonal matrices and permutations. Include any one of them when $d\ge2$. In dimension one the empty list suffices.

One nonidentity transvection suffices in each nonzero symplectic factor, by the proof of Lemma~\ref{few}. Here there is no assumption that a binary character vanishes on an orthogonal subgroup, so we retain this transvection even over $\F_2$. For a sharper statement the symplectic list can be dropped outside dimensions two and four over $\F_2$. Indeed add parameters over larger fields. In dimension at least six over $\F_2$ take a totally isotropic three-space $U$. The seven nonidentity transvections with directions in $U$ commute. Their product is the identity, since in coordinates on $U$ the matrix $\sum_{0\ne v\in U}vv^\trp$ vanishes. A diagonal entry counts four vectors and an off-diagonal entry counts two. The common class is killed by seven as well as by two.

\subsection{Hermitian factors}
Use an orthonormal basis in a Hermitian space over $E$ with involution $\sigma$, fixed field of order $t$ and pairing $H$ linear in the second slot. Include one swap of orthonormal basis vectors if the dimension permits. To prove sufficiency we show that the group is generated by its conjugates and line scalings of norm one. The latter have order dividing $t+1$.

Given unit vectors $v,w$ with $H(v,w)\ne0$, choose $c$ of norm one so that $d=v-cw$ has nonzero length. Indeed the bad equation is
\[
          c H(v,w)+c^{-1}H(w,v)=0.
\]
There are at most two bad choices among $t+1\ge3$. For $\alpha=H(d,v)$ we have $\alpha+\alpha^\sigma=H(d,d)\ne0$. The transformation
\[
                    z\longmapsto z-d\,H(d,z)/\alpha
\]
fixes $d^\perp$ and multiplies $d$ by $-\alpha^\sigma/\alpha$. It is an isometry taking $v$ to $cw$. A further line scaling takes this to $w$. If the original pairing is zero, interchange the orthogonal unit vectors and fix their perpendicular complement. This is a conjugate of the chosen swap since any orthonormal pair extends to a basis. Align one vector by these operations and induct on its complement. This is a generation proof, so there is no algorithmic need to find the entire cyclic group of scalings.

\subsection{Quadratic factors}
Let $P$ be nonsingular with polar $B$. We give details because the rank-two and rank-four cases occur even for very small systems. For $P(v)=1$ the symmetry
\[
                   s_v(x)=x+B(x,v)v
\]
is an involution preserving $P$. Outside dimension four over $\F_2$, these symmetries generate and form a single conjugacy class. In the exceptional dimension and field simply list all the isometries by testing the $2^{16}$ matrices. This is a constant amount of work for each such factor.

For generation, start with two distinct unit vectors $x,y$. If $B(x,y)\ne0$, normalize $x+y$ to have length one. Its symmetry takes $x$ to $y$ since $P(x+y)=B(x,y)$. For orthogonal unit vectors distinctness implies independence. Seek $z$ with
\[
          B(x,z)=B(y,z)=1,\qquad P(z)\ne0.
\]
The first two conditions cut out a nonempty affine space. For $|E|>2$ vary a point by a multiple of $x$. The length polynomial is quadratic with leading coefficient one so there is a valid choice. Over $\F_2$ in dimension at least six the direction space $\langle x,y\rangle^\perp$ has radical $\langle x,y\rangle$ and thus positive polar rank. An identically zero length on the affine space would force its second differences to vanish there, contradicting this rank. Independent orthogonal vectors cannot occur in a symplectic plane. Using the normalized $z$ as intermediate vector gives transitivity in all required cases and proves conjugacy.

Fix a unit vector $v$. Its stabilizer acts on the symplectic space $v^\perp/Ev$. Any transvection there along a nonzero $\bar w$ with parameter $a\ne0$ lifts to a symmetry fixing $v$. Indeed add a multiple of $v$ to $w$ to make its length $a^{-1}$, then use the symmetry along $\sqrt a\, w$. The induced group is the full symplectic group. An element in the kernel fixes $v^\perp$ pointwise, since adding a multiple of $v$ to a vector in $v^\perp$ preserves length only for the zero multiple. A partner pairing to one can then change only by $cv$, with $c^2+c=0$. The two possibilities are the identity and $s_v$. This proves generation. It also gives the independent order formula in dimension $2l$ and type $\sigma$,
\[
      2(Q^{2l-1}-\sigma Q^{l-1})|\Sp_{2l-2}(E)| .
\]
The first factor after two counts unit vectors by~\eqref{zeros}, since all nonzero lengths occur equally often by scaling. The reasoning proves the formula outside the enumerated case, where the recursion in Section~\ref{classical} still applies.

\begin{proposition}\label{detectors}
For any category comparison of Sections~\ref{diagrams}--\ref{refine}, a list detecting binary characters of the augmentation-one unitary group can be constructed in deterministic polynomial time. This also holds for its projected comparison group on named vertices.
\end{proposition}
\begin{proof}
Use the lists above for the factors of $L$, lift by Proposition~\ref{resimage} using $L_0=L$, and add the lifted bases of the layers $P_i$ of the radical kernel. Apply Lemma~\ref{pass}, first to the residual map, then to the projection. The only enumeration not replaced by linear algebra or the lifting algorithm is of constant size.
\end{proof}

\subsection{Joint images with multiplicative data}
Suppose also that $\chi:G\to(k^\times)^h$ is a homomorphism. Then
\[
          \im(\partial,\chi)=\im\partial\times\im\chi .
\]
Indeed $g^q$ has additive image zero and multiplicative image $\chi(g)$. The power $g^{1-q}$ has additive image $\partial(g)$ and trivial multiplicative image. Powers require only $O(\log q)$ group operations and inversion. For any target pair in the image its fiber has size $|G|/(|\im\partial||\im\chi|)$. In this formula the image size of $\chi$ refers to the joint image. Typically it cannot be replaced by a product over the individual coordinates.

For example take two named lines and one specified nonzero pairing between them. The comparison group of the object with itself consists of the pairs $(a,a^{-1})$. Each image on a line is the full group but the joint image has size $q-1$. Adding a free shear on an auxiliary two-space and reading its shear coordinate as an additive character multiplies the order and the joint image size by $q$. One realizes that shear group by fixing the first basis vector and the second coordinate functional of the two-space. This small example illustrates both the coprime splitting and the dependence among determinants.

\section{The field of linearity in a comparison}
The square map on $k$ is linear over $\F_2$. It need not be linear over $k$. Treating squares as binary linear functions allows us to compare some families for which the method of Section~\ref{spaces} would require many branches. There is a cost to changing scalars. A determinant over the binary field contains no information about a determinant over $k$.

\subsection{Retaining named field actions}
Consider a diagram over $\F_2$ with certain primal spaces $M_j$ also carrying specified $k$-vector space structures. Impose the linear arrows of multiplication by every member of a binary basis of $k$ on each such vertex. The extra $s$ matrices per vertex force all primal maps there to be $k$-linear, by additivity in the scalar. An isomorphism over the binary field respecting these arrows is an isomorphism over $k$. It is harmless if the actual diagram has other spaces with no $k$-structure at all.

We will also use this device inside categories with supplementary triangular blocks. It suffices that projection to the designated primal maps is linear and respects identities and composition, and that all these maps commute with $k$. The base algebra $R$ and its radical can be taken over $\F_2$. Variables for the $k$-valued forms may now be measured by all the binary coordinates of each value. Scalar equality follows from equality of these coordinates.

\begin{lemma}\label{larger}
In the indicated setting, without restrictions on $|k|$, the binary character list of Proposition~\ref{detectors} is available in time polynomial in the binary input length. In time polynomial in that length and $q$ one can supplement it by a list whose $k$-determinants generate the joint image on all designated vertices.
\end{lemma}
\begin{proof}
The first assertion follows directly from the binary algorithm. For the second, $J^iM_j$ is a $k$-space since the $R$-action commutes with $k$. Each successive quotient is a module for the binary semisimple algebra with commuting $k$-action. Hence the $k$-determinant on all the quotients together defines a character of the full group
\[
             \prod_i\GL_{t_i}(E_i)
\]
of units of $R/J$, before restriction to $L$. It gives the desired determinant by triangularization. Each elementary addition in such a factor has order two and trivial image in $k^\times$. These additions generate the special linear subgroup. For clarity, elimination reduces to a diagonal matrix and two opposite scalings can be eliminated by the identity
\[
 \begin{pmatrix}0&a\\a^{-1}&0\end{pmatrix}
 =
 \begin{pmatrix}1&a\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\a^{-1}&1\end{pmatrix}
 \begin{pmatrix}1&a\\0&1\end{pmatrix}.
\]
Multiply by the same identity with $a=1$ to obtain the diagonal pair. Thus the joint character factors through the field determinants on the matrix factors. This argument works even when $k$ is not a subfield of $E_i$.

Restrict now to $L$. The orthogonal and symplectic factors have determinant one by their polar equation. On an exchanged pair the determinants are related by inverse and field identification. The first determinant varies freely in $E^\times$. On a Hermitian factor the determinant takes exactly the norm-one values by using a single diagonal scaling in an orthonormal basis.

It remains to supply generators for the portions seen by a map to $(k^\times)^h$. Factor $q-1$ by trial division. For each prime $\ell$ obtained and each of the cyclic groups of orders $|E|-1$ or $\sqrt{|E|}+1$ just described, construct an element of order the full $\ell$-part of that order. The repeated extraction argument in Section~\ref{detthmsec} works in $E^\times$ up to precisely this power. In the Hermitian case the resulting element lies in the norm-one subgroup by uniqueness of a subgroup of each order in a cyclic group. Skip trivial parts. Each root polynomial has degree at most $q-1$. Use the corresponding diagonal changes and their partners and lift each residue. Components of coprime order have zero contribution to the character. This proves the assertion.
\end{proof}

For a fixed number $h$ of vertices, one can now list the joint image together with witnesses by a search of its multiplication table on at most $(q-1)^h$ elements. Start from the identity. On adding the image of a generator to the search, store a word for each newly reached value by retaining its predecessor and the latest generator. In a finite group positive words suffice. Evaluating each word on the source gives the requested witness. With the coprime splitting following Proposition~\ref{detectors} these witnesses also suffice to enforce an additive condition.

\begin{remark}
The bound polynomial in $q$ is used only for the unrestricted list of $k$-determinants in this mixed setting. Without those determinants we retain the bound polynomial in $s$. In the original situation with $R$ already a $k$-algebra the stronger fixed-number result of Theorem~\ref{detthm} applies. The distinction matters if the equation list has one entry over a very large field.
\end{remark}

\subsection{Why one cannot read only the binary determinant}
Let $E=\F_{16}$ act by multiplication on the underlying binary space of $E$. Every nonzero multiplication has binary determinant one. With the $E$-structure visible, the determinant is the multiplier itself. With the intermediate $\F_4$-structure visible, the determinant of multiplication by $u$ is $u^5$. The three images have sizes one, fifteen and three. All operators in the example commute with the chosen scalar action.

A second issue is that field conjugation matters to a joint image. On a second copy of the line give $E$ the twisted action $a\cdot x=a^2 x$. A common multiplier $u$ now has determinant $u^8$ on this copy when calculated in its twisted basis, since $(u^8)^2=u$. The two $E$-determinants range over $(u,u^8)$, still a group of order fifteen. Formula~\eqref{module} applied as though both modules had the same central action would give the wrong pairs. The proof of Lemma~\ref{larger} uses the actual action on the designated vertices and avoids that substitution.

\subsection{Quadratic constraints on a constructed space}
Let $P$ be a linear representation of our two-object category. Thus $P(i)$ is a based binary space and each morphism $u:i\to j$ gives $P(u):P(i)\to P(j)$, linearly in $u$, compatible with products and identities. No adjoint on the individual spaces is assumed. Suppose quadratic forms $Q_i$ on $P(i)$ have polar matrices $B_i$ satisfying
\begin{equation}\label{polarfun}
        P(u^*)^\trp B_i=B_j P(u)
          \qquad(u:i\to j).
\end{equation}
This is imposed for all morphisms. An equality verified only for isomorphisms could fail to define a category after adjoining the next variables.

\begin{proposition}\label{fun}
There is a category of the same kind whose augmentation-one unitaries project exactly to the old ones preserving $Q_i$. For $\dim P(i)=\dim P(j)=d$ the common fiber has size $2^{d(d+1)/2}$. Constructions of polynomial dimension in explicit linear coordinates preserve the polynomial bounds.
\end{proposition}
\begin{proof}
Take $a=P(u)$ and $b=P(u^*)^\trp$. These maps are both linear in $u$ and both preserve composition because the second reverses order twice. They interchange under transposed adjunction. Adjoin one free matrix $T:P(i)\to P(j)^*$ and use the triangular block multiplication of Lemma~\ref{encoding}, keeping all old operations on $u$. For the bottom component of the adjoint use~\eqref{twisted} with representatives of $Q_i,Q_j$. The compatibility~\eqref{polarfun} is exactly what makes the operation square to the identity. The proof of Lemma~\ref{encoding} verifies the product identity. For a unitary $u$ the new condition reduces to a symmetrization equation for $a^\trp T$. It is soluble exactly for equality of the quadratic forms, and the kernel consists of symmetric matrices as stated. An isomorphism of the original objects would induce an isomorphism on the representations, so unequal dimensions can be rejected whenever we require an isomorphism.
\end{proof}

The representation in the next section is a subspace cut out by annihilating an entire family of possible changes to a list of equations. The extra quadratic condition will enforce simultaneous solvability for those changes. In particular its fiber size uses the dimension after taking the annihilator.

\section{Prescribing two quotient maps}\label{pinq}
Let $F:X\to\Quad(V)$ be linear over $k$. Write
\[
       T(x,v,w)=F_x(v+w)-F_x(v)-F_x(w).
\]
We ask for $f:X\to X'$ and $g:V\to V'$ invertible such that $F'_{fx}(gv)=F_x(v)$. Fix $A\subset X$ and $W\subset V$ with
\begin{equation}\label{van}
                         T(A,W,W)=0.
\end{equation}
Give corresponding primed spaces and fix the comparisons of $X/A$ with $X'/A'$ and $V/W$ with $V'/W'$. This entails transport of $A,W$ themselves. We do not prescribe their individual maps or choose compatible lifts of the quotient maps.

\begin{theorem}\label{pinned}
Under these prescriptions, decision, exact counting and construction take deterministic polynomial time in the binary input length. In time polynomial also in $q$ we can list counts and witnesses separately for all attainable pairs $(\det f,\det g)$.
\end{theorem}

The result includes unrestricted comparison of an arbitrary number of ordered forms by taking $A=0$ and $W=V$ and specifying the whole label comparison. It also allows large kernels of the polar family on either side. The proof develops the argument of~\cite{mp2}. We give the construction with explicit attention to how data transform when one passes from a self comparison to a comparison of two different objects.

\subsection{Splittings and coefficients}
Reject mismatched dimensions, singular quotient prescriptions and failure of the primed vanishing condition. Identify the quotient spaces by the prescribed comparisons and choose independent splittings
\[
                  X=A\oplus U,\qquad V=W\oplus L
\]
and their primed analogues with the same $U,L$. The required maps have matrices
\[
            \begin{pmatrix}a&b\\0&I\end{pmatrix},\qquad
            \begin{pmatrix}w&c\\0&I\end{pmatrix}.
\]
Here $a,w$ are the maps on the subspaces. Each pair is uniquely the product of its diagonal maps and a source shear
\begin{equation}\label{shear}
  (x,u)\mapsto(x+p_u,u),\qquad (v,l)\mapsto(v+t_l,l),
\end{equation}
where $p:U\to A$, $t:L\to W$ are $k$-linear. Indeed $p=a^{-1}b$ and $t=w^{-1}c$.

Use $u,l,l'$ as basis indices of $U,L$, ordering distinct pairs $l<l'$. The functions below have variables $x\in A$, $v,v'\in W$. The leading entries are
\begin{align*}
 R(x,v)&=F_x(v),\\
 P_l(x,v)&=T(x,v,l),\\
 B_u(v,v')&=T(u,v,v').
\end{align*}
The middle entries are
\begin{align*}
 M_l(x)&=F_x(l),&
 N_{ll'}(x)&=T(x,l,l'),\\
 C_{ul}(v)&=T(u,v,l),&
 D_u(v)&=F_u(v).
\end{align*}
The last entries are the quadratic forms $F_u|_L$. We call these the top entries. The order of the names reflects the order in which comparisons will be imposed.

These entries determine the whole polynomial family. For example, at $x\in A$, $v\in W$, $z=\sum_l z_l l$, the equality
\[
 F_x(v+z)=R(x,v)+\sum_l z_l P_l(x,v)
              +\sum_l z_l^2M_l(x)
              +\sum_{l<l'}z_lz_{l'}N_{ll'}(x)
\]
is the quadratic expansion. For a basis vector $u$ of $U$ use $D_u(v)+\sum_l z_l C_{ul}(v)+F_u(z)$. Extend in the label variable by linearity.

The entry $R$ is additive in $v$ by~\eqref{van}, with scaling $R(x,cv)=c^2R(x,v)$. Thus it is binary bilinear. The two remaining leading families are bilinear over $k$. The first three middle families are linear in their respective variables. The last family is quadratic, with polar $B_u$. These facts account for retaining the leading polar even though it is already determined by a middle entry.

\subsection{Shear calculation}
Shears leave the leading entries unchanged. For instance $P_l(x,v)$ receives $T(x,v,t_l)=0$ and $B_u(v,v')$ receives $T(p_u,v,v')=0$. Their effects on the middle entries, in the order $M,N,C,D$, are the following increments:
\begin{align}
 &P_l(x,t_l)+R(x,t_l), \label{incm}\\
 &P_l(x,t_{l'})+P_{l'}(x,t_l), \label{incn}\\
 &B_u(v,t_l)+P_l(p_u,v), \label{incc}\\
 &R(p_u,v). \label{incd}
\end{align}
For~\eqref{incm} expand $F_x(l+t_l)$, retaining the square term. In~\eqref{incn} the new term involving both $t_l,t_{l'}$ vanishes. In~\eqref{incc} the only omitted cross term is $T(p_u,v,t_l)$ and vanishes for the same reason. Finally $F_{u+p_u}(v)=F_u(v)+R(p_u,v)$. These formulas apply to the basis entries. They do not assert that a quadratic polynomial in the full $L$ variable is determined by its values on that basis alone.

Choose a basis of binary linear functionals on $k$. For every middle entry and each scalar component take a separate copy of the binary dual of its argument space, $A$ or $W$. Denote the direct sum by $C$. Each increment is binary linear in that argument and in the shear parameters separately. The increments therefore give a binary linear map
\[
 \Phi:\Hom_k(U,A)\oplus\Hom_k(L,W)\longrightarrow C .
\]
This map uses the leading entries alone. Put $E=(\im\Phi)^\perp\subseteq C^*$. Thus $E$ consists of tuples of primal vectors whose total evaluation on every permitted shear increment is zero. Their dimensions and a basis can be obtained by elimination.

\begin{remark}
A shear must be common to all entries. Projecting $\im\Phi$ separately to each summand could accept a set of incompatible changes. Already the map $t\mapsto(t,t)$ has onto projections but misses the vector $(1,0)$. In the present problem, for example, a single $t_l$ appears in every $C_{ul}$ at that $l$. The annihilator of the joint map preserves exactly these dependencies.
\end{remark}

\subsection{A representation on the annihilator}
Build the category for the leading bilinear diagram over $\F_2$ on $A,W$, imposing scalar action as above. For each binary coordinate of each leading entry include that bilinear pairing. If $d$ is a morphism, use $d$ itself for its primal maps when the domain specifies the slot. Each leading component $H$ satisfies
\begin{equation}\label{primal}
                 H'(d v,v')=H(v,d^*v')
\end{equation}
by the linear arrow conditions of Section~\ref{diagrams}. Interchanging the slots gives the corresponding identity for transposes. The primal maps of $d^*$ are also $k$-linear by the dual equations. They need not be inverses of the maps of $d$.

The componentwise primal maps on $C^*$ carry $E$ to $E'$. To see this, evaluate a target shear increment at the image of a source tuple. Formula~\eqref{primal} moves the primal map from the tested vector to the other argument, turning each $t_l'$ into $d^*t_l'$ and each $p_u'$ into $d^*p_u'$. Because the same adjoint is used at every occurrence, these are the parameters of one source shear. The total evaluation therefore vanishes for every element of $E$. Write $E(d)$ for the restriction. The restrictions preserve composition, identities and linear combinations. This proves that $E$ is a representation of the category.

On $C^*$ define a binary quadratic form by evaluating each original middle component on its own vector and summing. A binary linear function is represented by the square of that function. This convention gives the same evaluations and a homogeneous quadratic polynomial. In particular $D_u$ gives a binary quadratic form on restriction of scalars, since its polar is bilinear over $k$ and each binary coordinate is linear over $\F_2$. Restrict the total form to $E$ and call it $Q_E$. Its polar is just the sum of the corresponding components of $B_u$ in the slots belonging to $D_u$. Consequently~\eqref{primal} implies~\eqref{polarfun} on $E$ for every morphism.

\begin{lemma}\label{middle}
A unitary isomorphism of the leading diagram occurs as the diagonal part of a comparison through the middle entries exactly when $E(d)$ preserves the two forms $Q_E,Q_{E'}$. Each successful diagonal part has $2^{\dim_{\F_2}\ker\Phi}$ shear lifts through the middle.
\end{lemma}
\begin{proof}
Pull the target middle functions back by the diagonal isomorphism and subtract the source middle functions. Even for the $D_u$ slots the result is binary linear since their polars agree. We obtain an element $z\in C$. Pulling back further by a source shear changes this difference by $\Phi(p,t)$ because the pulled-back leading entries are the source ones. Thus a solution exists precisely for $z\in\im\Phi$.

For $v\in E$ its evaluation is $Q_{E'}(E(d)v)-Q_E(v)$, by the sum defining the two quadratic forms. Vanishing for all these vectors is equivalent to membership by double annihilation, and equality of evaluations on binary points is equivalent to equality of the homogeneous quadratics. The count follows by rank and nullity.
\end{proof}

Apply Proposition~\ref{fun} and solve the enlarged category problem. Reject on an unequal representation dimension or insolubility. Otherwise let $j=\dim_{\F_2}E$, $b=\dim_{\F_2}\ker\Phi$ and let $N_*$ be the number of unitary comparisons of this enlarged category. The number through the middle is
\begin{equation}\label{middlecount}
                      N_0=N_*\,2^{b-j(j+1)/2}.
\end{equation}
One can divide the triangular multiplier first. Every projected witness extends by solving the single linear system for its shear.

\subsection{Recovering the top entries}
Write $G_0$ for the source group of comparisons through the middle. These comparisons form a group because the omitted terms comprise exactly the space
\[
                  D=\Hom_k(U,\Quad(L))
\]
pulled back from the two quotients. All the allowed maps act as the identity on these quotients, hence fix each member of $D$ under pullback. In particular if $c=(f,g)$ is any cross comparison through the middle then $c^*F'-F\in D$. For $u\in G_0$,
\[
 (cu)^*F'-F=u^*(c^*F'-F)+(u^*F-F)
           =(c^*F'-F)+(u^*F-F).
\]
This is~\eqref{disp} over the binary field. The displacement can be computed by actual substitution on the top slots. No linearity in individual shear coordinates is required here.

For a detecting list of $G_0$, project the unitary list from Proposition~\ref{detectors} to the allowed diagonal maps. Solve for one shear over each projection. Adjoin a binary basis of $\ker\Phi$ as pure shears. The diagonal projection is a group epimorphism to the allowed diagonal subgroup, with kernel precisely those pure shears. That subgroup in turn is a quotient of the enlarged unitary group. Lemma~\ref{pass} proves detection. In particular this argument does not require the chosen shears to compose according to any fixed rule.

Compute the span of the top displacements of this list. If the displacement of $c$ is outside the span, return zero. If it belongs to the span, realize its expression by a product and compose $c$ on the right by that product. The number of full comparisons equals~\eqref{middlecount} divided by the size of the span. For determinant data, supplement the diagonal list by Lemma~\ref{larger}, solve again for a shear over each new projection, and use the joint image calculation in Section~\ref{extra}. A pure shear has determinant one on both spaces. The absolute determinants of the initial cross comparison are computed back in the original bases, including the changes of quotient coordinates. This proves Theorem~\ref{pinned}.

\subsection{A small test with a nontrivial top displacement}
Work over $\F_2$ with $X=U$ a line, $A=0$ and $W,L$ lines with coordinates $v,z$. Specify identity quotient maps. Compare
\[
                  F(v,z)=v^2,\qquad F'(v,z)=v^2+z^2 .
\]
The leading entries are zero. The middle entry $D$ is the same on both sides, and both choices $v\mapsto v+t z$ pass the middle test. On the top, however, the difference is $(1+t^2)z^2$. Only $t=1$ succeeds. In the corresponding source group the displacement map is $t\mapsto t^2$, with image of size two. This explains the last division of the count.

If we change the common $v^2$ term to $v^2+vz$ and retain the extra $z^2$ on the target, the shear changes the top by $(t^2+t)z^2$, zero over $\F_2$. The same count through the middle now leads to rejection. Over $\F_{2^s}$, with the same prescribed quotients, the middle cross coefficient forces the scalar on $W$ to equal one. For a target difference $\lambda z^2$ the final condition becomes $\Tr_{k/\F_2}\lambda=0$, with two choices on success. This is the same binary equation seen in the local algebra of Section~\ref{count}, arising here in the last comparison of the actual polynomials.

\section{Three independently varying spaces}\label{pin3}
Let $T:X_1\times X_2\times X_3\to k$ be trilinear. A comparison to $T'$ is a triple $g=(g_1,g_2,g_3)$ of invertible linear maps with $g^*T'=T$. Suppose we have subspaces $A_i\subseteq X_i$ with $T(A_1,A_2,A_3)=0$. As in the previous section give corresponding primed data and prescribe the three quotient maps. The three arguments here are independent. Mixing the two variable arguments in a quadratic encoding would generally change the answer.

\begin{theorem}\label{tripin}
For trilinear comparisons with these quotient maps prescribed, there is a deterministic polynomial-time algorithm in the binary input length for decision, counting and construction. The same holds with prescribed determinants on all three spaces, over varying binary extension fields.
\end{theorem}
\begin{proof}
Choose splittings $X_i=A_i\oplus U_i$, again identifying the primed quotients by the prescriptions. Use $a_i$ for an argument in $A_i$, $u_i$ for one of the basis vectors of $U_i$ and $t_i:U_i\to A_i$ for a shear parameter. The leading forms are the three lists
\[
 H_{u_1}(a_2,a_3),\quad H_{u_2}(a_1,a_3),\quad
 H_{u_3}(a_1,a_2),
\]
obtained by fixing the named basis vector in $T$. The middle functions are
\[
     M_{u_2u_3}(a_1),\quad M_{u_1u_3}(a_2),\quad
     M_{u_1u_2}(a_3)
\]
obtained by fixing two. The top array is $T$ on $U_1\times U_2\times U_3$. Together with the vanishing assumption this describes $T$.

All leading forms stay unchanged under shears. The middle increment on the first space is
\[
  H_{u_3}(a_1,t_2u_2)+H_{u_2}(a_1,t_3u_3).
\]
The other two increments are obtained by permuting the named slots. In each case the term with both shears vanishes. Take the direct sum of the indicated dual spaces over $k$ and the joint increment map $\Phi$ into it. In the dual of this sum form the annihilator $E$ of the image. For the category of the leading pairings over $k$, equation~\eqref{primal} again shows that the componentwise primal maps preserve $E$. Here every coordinate of the middle row is linear over $k$. Their total evaluation defines a single linear functional $\lambda$ on $E$.

To impose preservation of $\lambda$ we give a direct linear construction. On morphisms $d$ impose
\[
 \lambda' E(d)=\eps(d)\lambda,\qquad
 \lambda E(d^*)=\eps(d)\lambda'.
\]
These constraints preserve identities and composition by functoriality, and they interchange under adjunction. On a unitary isomorphism of augmentation one the second equality follows from the first. By double annihilation the first is precisely solvability for a common source shear. This construction has no auxiliary triangular multiplier. The number of choices for each shear system on success is $q^{\dim_k\ker\Phi}$.

Apply the category solution over $k$. On each allowed diagonal comparison solve for the shear, and adjoin a binary basis of the pure shear kernel to a lift of the detecting list. The proof of Lemma~\ref{middle} and the top displacement proof apply verbatim with the top space replaced by the trilinear forms on the three quotients. The resulting additive character still has binary target after restriction of scalars. For determinants use Theorem~\ref{detthm} on the three $A_i$. Recover determinants of cross maps by the prescribed quotient maps and the fixed basis changes. In particular the determinant witness can be chosen without enumerating $k^\times$. To adjust its top displacement, use the corrections raised to $1-q$ as in Section~\ref{extra}, which leaves all three determinants unchanged. This also proves the count by the coprime splitting.
\end{proof}

\subsection{An equivalent quadratic formulation}
There is another way to see exactly what has been imposed. Take $X=X_1$ and $V=X_2\oplus X_3$ and define
\[
               F_x(y,z)=T(x,y,z).
\]
The polar form is $T(x,y,z')+T(x,y',z)$. Use $A=A_1$ and $W=A_2\oplus A_3$. Ordinary quadratic comparison would permit linear changes mixing $X_2$ and $X_3$. To obtain precisely our comparison, require the variable map to commute with the projection onto $X_2$ parallel to $X_3$.

In the chosen splittings the projection has diagonal blocks on $W$ and the quotient. This adds a linear arrow on $W$ in the leading diagram and restricts the shear to the direct sum
\[
                 \Hom_k(U_2,A_2)\oplus\Hom_k(U_3,A_3).
\]
The restriction is compatible with the adjoint argument in~\eqref{primal}, since the adjoint also commutes with the block projection. Thus the representation proof of the preceding section works directly. It uses binary coordinates and has a weaker determinant running time. The direct trilinear construction keeps the $k$-linear structure visible.

\subsection{Prescriptions forced by covectors}
We will use Theorems~\ref{pinned} and~\ref{tripin} when given equations on covectors. For finite ordered lists $v_i\in X^*$ and $v_i'\in X'^*$ of the same length, put
\[
           A=\bigcap_i\ker v_i,\qquad A'=\bigcap_i\ker v_i'.
\]
Requiring $v_i'g=v_i$ for every $i$ defines a unique quotient isomorphism $X/A\to X'/A'$ exactly when the two lists have the same linear relations. Indeed the evaluation maps into the common coordinate space have kernels $A,A'$. Their images are the annihilators of their respective spaces of relations. Matching images supplies the quotient identification and gives both necessity and sufficiency.

If the two variable slots of a polar tensor are tied, lists from these slots must be concatenated before applying this rule. Testing independence within each slot separately is insufficient. For example the same source covector in the two slots cannot be sent to two distinct target covectors. The concatenated kernel is the intersection of the two kernels, which preserves the required vanishing by restriction.

The quotient method also explains why the dimensions of the ambient spaces can be much larger than the number of prescribed covectors. Once the lists are matched, potentially many extensions remain to be counted. The polynomial algorithm counts them all at once, including the shears.

\subsection{A rank-one example with joint determinants}
For nonzero $T=v_1\otimes v_2\otimes v_3$ use bases in which each $v_i$ is the first coordinate. For a self comparison the first rows of the three maps have to be $\lambda_i v_i$ with $\lambda_1\lambda_2\lambda_3=1$. This follows from uniqueness of the lines in a nonzero decomposable tensor, or by applying the three contraction kernels. For dimensions $d_i\ge1$ the full count is therefore
\[
            (q-1)^2 \prod_i q^{d_i-1}|\GL_{d_i-1}(k)|.
\]
For fixed $\lambda_i$ each map is arbitrary on the hyperplane subject to invertibility and has $q^{d_i-1}$ possible shears. Its determinant is $\lambda_i$ times the hyperplane determinant. If every $d_i=1$, attainable triples satisfy product one. If at least one $d_i>1$, every triple is attained. Indeed choose the forced scalars on one-dimensional factors, choose the other scalars with product as required, then supply the remaining determinants individually on the hyperplanes. The same two cases follow from the determinant character of the full group.

This example illustrates a point used below. Pinning individual covectors can remove a genuine scalar freedom. When we sum over branches the scalars must be restored exactly once. Projective lines without representatives would require an additional calculation.

\section{Finding small quotient prescriptions}\label{short}
We now remove the supplied subspaces and quotient maps. A good parameter is the slice rank of a form in three arguments. For a quadratic family we use the slice rank of its polar tensor with the two variable arguments regarded as independent in this definition. We reimpose the common variable map when comparing the family.

\subsection{Minimal vanishing tuples}
Let $D:V_1\times\cdots\times V_d\to k$ be multilinear, $d\ge2$. A slice in mode $i$ is the product of a linear functional on $V_i$ and a multilinear form on the other factors. The slice rank $s(D)$ is the minimum number of slices summing to $D$. We will use
\begin{equation}\label{slice}
  s(D)=\min_{D(A_1,\ldots,A_d)=0}
           \sum_i\operatorname{codim}_{V_i} A_i .
\end{equation}
Indeed given slices, intersect the kernels of the linear factors in each mode. Conversely choose a complement to each $A_i$ and expand in adapted bases. Assign each surviving monomial to its first variable in a complement, grouping all monomials assigned to the same complement coordinate. Each group is one slice. The construction also recovers a decomposition from a successful tuple of spaces.

A vanishing tuple is maximal if no one member can be enlarged with all other members fixed. Every minimum-codimension tuple is maximal. For such a maximal tuple,
\begin{equation}\label{fullspan}
 \operatorname{span}\{D(a_1,\ldots,-,\ldots,a_d):
                        a_j\in A_j,\ j\ne i\}=A_i^\perp .
\end{equation}
Vanishing gives containment. A strict containment would allow the adjunction to $A_i$ of one additional vector annihilating the span.

The important point is that the covectors in~\eqref{fullspan} can be found without knowing the subspaces $A_j$. We give the details of a deterministic search from the frequent contraction argument of~\cite{mp4}. The number of slots $d$ in the search is fixed. The applications to isomorphism will only use three.

\subsection{A frequency bound for entire spans}
In a fixed output mode $i$ write $B$ for the map obtained by contracting every other slot. For a covector $z\in V_i^*$ put
\[
                          P(z)=\Pr[B(v)=z]
\]
for independent uniform entries in the other spaces. For $h\ge1$ define
\[
                     \tau=2^{-(d-1)}q^{-h}.
\]
Suppose for some input subspaces of codimensions $a_j$, $j\ne i$, the contraction values on their product lie in a space of dimension $c$ and $c+\sum_{j\ne i}a_j\le h$.
\begin{lemma}\label{heavy}
The values on the product with global probability at least $\tau$ span all the values on the product.
\end{lemma}
\begin{proof}
Otherwise a scalar functional vanishes on the proposed span but is nonzero on one of the values. Its composition with $B$ is a nonzero multilinear form on the product of the chosen input subspaces. On these subspaces the probability of a nonzero value is at least $(1-1/q)^{d-1}$. Indeed in the first slot avoid the kernel of contraction into the remaining tensor space and continue by induction.

The corresponding unconditional probability coming just from the indicated subspaces is at least
\[
             2^{-(d-1)}q^{-\sum_{j\ne i}a_j}.
\]
It is distributed among at most $q^c$ values, each outside the proposed span. At least one has global probability at least $\tau$, a contradiction.
\end{proof}

This is a spanning estimate. We do not require every value occurring in the restricted product to be frequent. The latter demand would already weaken the simple counting argument, since one could have a very large probability at zero and many rare nonzero values.

\subsection{Deterministic approximation without visiting all outputs}
Let $0<\delta<1$. On $k^n$ choose a multiset whose average against every nontrivial additive character has absolute value at most $\delta$. For $n=0$ the zero element suffices. Otherwise take an extension $E/k$ of minimal positive degree such that $|E|\ge n/\delta$. For all $a,b\in E$ include the vector
\[
             \left(\Tr_{E/k}(a b^j)\right)_{0\le j<n}.
\]
Indeed every nontrivial character is given by an absolute trace of an inner product with a nonzero coefficient vector over $k$, followed by the binary sign. For fixed $b$, averaging over $a$ gives zero except at roots of the nonzero polynomial with these coefficients. There are at most $n-1$ roots. This proves the bias estimate.

The construction costs polynomial time in $n,q,1/\delta$. For example one may search through all monic polynomials of the required degree and trial divide by monic polynomials through half that degree. Existence of the finite extension and $|E|\le q\max(1,n/\delta)$ give the stated bound. We use this particular cost only when a power of $q$ is allowed.

Evaluate $B$ on the product of independent such multisets in its $d-1$ arguments. For any additive character of its output, replacing one uniform argument at a time changes the expectation by at most $\delta$ per argument. This follows by conditioning on all the others. The resulting character in the one argument is either trivial, with no change, or has bias at most $\delta$. For every possible $z$, character orthogonality gives
\[
 {\bf1}_{B(v)=z}=|V_i^*|^{-1}\sum_\chi
                   \chi(B(v))\overline{\chi(z)}.
\]
Consequently the empirical histogram $\widehat P$ satisfies
\begin{equation}\label{freq}
                   |\widehat P(z)-P(z)|\le(d-1)\delta
\end{equation}
simultaneously for every $z$. This identity is used for the proof only. Store the empirical nonzero entries by sorting sampled outputs. No enumeration of characters or of the dual space enters the procedure.

\subsection{Transport under every comparison}
Approximating the probabilities to a small additive error suffices to find spanning covectors. For isomorphism we require something further. A comparison must send permitted source letters to permitted target letters even if the samples were constructed in unrelated bases. Here is an explicit choice achieving that goal.

For each of two tensors to be compared, take
\[
        \epsilon=\tau^2/256,\qquad \delta=\epsilon/(d-1).
\]
In each corresponding pair of output modes choose the same threshold $\theta$ for the two histograms. Start at $\tau/2$ and take successive increments of $5\epsilon$ up to $\tau$. Delete every grid point at distance at most $2\epsilon$ from an empirical probability on either side. A contributing probability exceeds $\tau/3$ so the two histograms together delete at most $6/\tau$ grid points. A single probability deletes at most one point by the spacing. There are more than $6/\tau$ choices since $\tau/(10\epsilon)>6/\tau$. Take the first survivor.

Now the list of empirical probabilities above $\theta$ gives precisely the covectors whose true probabilities exceed $\theta$, by~\eqref{freq}. No true probability can equal $\theta$. Thus all covectors of probability at least $\tau$ are in the list and its size is at most $2/\tau$. Every tensor comparison transports these lists by inverse transpose, because it bijects the input tuples and carries the output covector accordingly. This works even when two of the input transformations of the comparison must agree.

For a single tensor we can pair it with itself. For the stabilizer calculations below always keep the lists already chosen for the original pair. Automorphisms of either tensor preserve the corresponding list, since its description as a set uses only a true probability threshold. All thresholds are rational with binary length polynomial in the input and $h$.

\begin{theorem}\label{minimum}
For fixed $d$ and nonzero $D$, all minimizing subspace tuples in~\eqref{slice} can be listed, and $s=s(D)$ computed, in
\[
                     q^{s^2+O_d(s)}\operatorname{poly}(N)
\]
time. The input is dense and no rank bound is supplied.
\end{theorem}
\begin{proof}
Try $h=1,2,\ldots$. At $h$ use the above lists and enumerate length-$h$ ordered sequences of covectors tagged by their modes. Require independence within a mode. In each mode take their common kernel and check vanishing by evaluating on basis tuples. Failure for all sequences leads to the next $h$. A success gives $s\le h$. At $h=s$, apply Lemma~\ref{heavy} and~\eqref{fullspan} to each minimizing tuple. A basis of each annihilator is available in the respective list, so every minimizing tuple appears. Finish the successful length and deduplicate by reduced row forms.

There are at most $(d\,2^d q^h)^h$ sequences and the sample calculation costs $q^{O_d(h)}\operatorname{poly}(N)$. Summing through $h=s$ proves the bound. For the zero tensor the full spaces give the unique minimizing tuple.
\end{proof}

The output describes spaces of linear factors. It does not enumerate all ways of choosing the multilinear cofactors of a minimum decomposition. For example, a term involving complement coordinates in two different modes can be assigned to either in the proof of~\eqref{slice}. A count of decompositions would have to address that extra freedom.

\subsection{How large can the full lists span?}
For three arguments a complementary dimension estimate will be useful. Write $B:X\times Y\to Z^*$ for a contraction. Assume that $T(X_0,Y_0,Z_0)=0$ with codimensions $a,b,c$ of sum at most $h$. Let $R=h+4$. Every listed value $w$ has a representative $B(x,y)=w$ with
\[
               \rank B(x,-)\le R,\qquad \rank B(-,y)\le R ,
\]
where $\rank$ denotes matrix rank. Indeed, conditioning on $x$, the probability of attaining the fixed value with the first rank larger than $R$ is at most $q^{-R-1}$. The other bad event has the same bound. Their sum is less than $q^{-h}/8$, the lower threshold for a listed value.

Modulo $X_0$ take a basis of the span of all images of first-slot arguments of rank at most $R$, with at most $a$ such arguments $u_i$ as lifts. Choose analogously at most $b$ lifts $v_j$ in the second slot. For the low-rank representative write $x=x_0+u$ and $y=y_0+v$ in these two spans modulo $X_0,Y_0$. Then
\[
 \begin{split}
 w&=B(x_0,y_0)+B(u,y)+B(x_0,v)\\
  &\in Z_0^\perp+\sum_i B(u_i,Y)+\sum_j B(X,v_j).
 \end{split}
\]
The dimension of the fixed containing space is at most $c+(a+b)R\le h(h+4)$. No calculation of the low-rank representatives is needed. The bound concerns one entire list, whereas Theorem~\ref{minimum} uses at most $h$ chosen letters across all lists.

\section{Counting disjoint branches}\label{branch}
Let $s$ be the slice rank of the source tensor, either trilinear with three independent maps or the polar tensor of a quadratic family. For the second case $s$ is computed with the variable slots independent and the comparison is required to use the same transformation in those slots.

\begin{theorem}\label{slicealg}
In both cases the number of comparisons and one witness when possible can be found in time
\[
                   q^{s^2+O(s)}\operatorname{poly}(N).
\]
For $s\ge1$ this bound also allows separate counts and witnesses for every attainable determinant tuple. For $s=0$ unrestricted counts and one witness take polynomial time in the binary input length, and listing all determinant tuples costs at most an additional polynomial factor in $q$.
\end{theorem}
\begin{proof}
Use the paired lists of Section~\ref{short}. At the first successful length choose just one successful source sequence. Enumerate the possible images of its successive letters from the target lists in the same modes. Retain only consistent relations and check the vanishing condition on the target kernels. For a polar tensor join the two variable lists and impose their combined relations and quotient prescription. For the label slot use its own list. The source vanishing persists on the intersection of the two variable kernels.

Each branch now gives a problem with prescribed quotient maps of the kind solved by Theorem~\ref{pinned} or~\ref{tripin}. The covectors are recovered from the quotient prescription, so every branch solution realizes exactly the stipulated sequence. Every genuine comparison appears because it carries the source letters to the target lists. It appears only once because the inverse transpose sends each source covector to one unique target covector. This is why the source sequence is fixed. Summing over all source sequences as well as all target sequences would count some solutions repeatedly.

The sample construction, source trials and target trials together satisfy the announced bound. In particular there is an addition of the two trial costs, since target trials begin after the one successful source sequence has been chosen. Each trial has only polynomial work in $q,N$ and this is absorbed when $s\ge1$. For the zero tensor test the target for zero too and take the full spaces as subspaces with no quotient data. For a zero polar tensor the square terms still have to be compared. Apply Theorem~\ref{pinned} directly with $A=X$, $W=V$.
\end{proof}

\subsection{The zero-polar case in closed form}
For this case write $m=\dim X$, $n=\dim V$. The form is $F_x(v)=x^\trp M v^{[2]}$, where the superscript denotes squaring each coordinate. The condition becomes
\[
                      f^\trp M' g^{[2]}=M .
\]
Two such matrices are equivalent precisely for equal rank $t$. Row and column operations construct a witness since entrywise Frobenius is bijective. In bases where the only nonzero block is an identity of size $t$, a self comparison preserves both radicals. Its two quotient maps are inverse transposes after squaring the second. Thus the group has order
\[
 |\GL_t(k)|\,|\GL_{m-t}(k)|\,|\GL_{n-t}(k)|\,
                 q^{t(m+n-2t)} .
\]
The exponent counts the two free blocks into the radicals. This formula includes $t=0$.

On the quotients the determinant pair is $(z^{-2},z)$ with $z\in k^\times$ if $t>0$. For $t=0$ put $z=1$. A positive-dimensional radical supplies a free multiplier in its own component. Consequently if $t>0$ and at least one radical is nonzero all pairs are attained, by perfectness. If $t=m=n>0$ the single relation is $\det f\,(\det g)^2=1$. If $t=0$ a zero-dimensional space has determinant one and all other components are free. Translate by the witness for cross comparisons. This gives a compact polynomial-time description including construction for any one determinant prescription, even when the field varies.

\subsection{Analytic rank}
For a trilinear form $T$ define its analytic rank by
\[
 \operatorname{ar}(T)=-\log_q
       \Pr_{x,y}\big[T(x,y,-)=0\big].
\]
This agrees with the definition by the bias of a nontrivial additive character, by first averaging over the last argument. The probability is positive, since $x=0$ suffices. Corollary 1.5 of Moshkovitz and Zhu~\cite{mz} gives
\[
             s(T)\le \left(3+\frac{2}{q-1}\right)
                         \operatorname{ar}(T).
\]
Thus Theorem~\ref{slicealg} has a bound $q^{O(a^2+a)}\operatorname{poly}(N)$ for analytic rank $a$. The consequence uses that external theorem. The slice-rank algorithm itself is independent of it. There is no need to compute the logarithm or to test an analytic rank promise. In particular for fixed field, analytic rank $O(\sqrt{\log N})$ suffices for a polynomial bound.

\subsection{Choosing the branches in an example}
Take a rank-one trilinear form $T(x,y,z)=\alpha(x)\beta(y)\gamma(z)$ with all three functionals nonzero. The output distribution on the last slot is supported on $k\gamma$. Each nonzero multiple has probability $(q-1)/q^2$, by counting solutions of $uv=c$. The value zero has probability $(2q-1)/q^2$. Thus all nonzero multiples are listed at $h=1$. For each choice of the output mode a single nonzero letter produces a minimum vanishing tuple.

If the chosen source letter is $\gamma$, its image is any nonzero multiple of $\gamma'$ for a rank-one target. We obtain $q-1$ successful branches, each giving the same count as the stabilizer fixing $\gamma$. In the self example of Section~\ref{pin3} that count is
\[
          (q-1)\prod_i q^{d_i-1}|\GL_{d_i-1}(k)|.
\]
Picking one source letter recovers the full count. Summing also over all successful source letters and all three modes would inflate the answer by $3(q-1)$.

For a quadratic example let $F_x(v)=\alpha(x) v_1v_2+L_x(v)^2$, where $L_x$ is additive in $x$ with $L_{cx}=\sqrt c\,L_x$. The polar slice rank is exactly one when $\alpha\ne0$ and the variables are independent. A valid source letter is $\alpha$. The single prescription matches the one-dimensional quotient of $X$ while retaining the entire variable space as $W$. Solving the remaining problem compares the square family as well. The number of independent square coefficients has no effect on the branch exponent.

\section{Using an ordinary tensor decision procedure}\label{oracle}
There is a different way to use the lists. In this section only, allow queries asking whether two plain trilinear forms are isomorphic under three independent general linear maps. Each query returns a single bit. We first describe exactly how to ask for a comparison with some marked covectors. We then explain why a decision oracle can reduce the exponent of $s$ even for an exact counting problem.

\subsection{Encoding the marked problem}
Use the tensor-system reduction of Chen, Grochow, Qiao, Tang and Zhang~\cite[Theorem 4.1]{cg}, for systems of tensors of order at most three. A system uses named spaces and their duals with one change of basis per space, so it includes linear maps, vectors and forms. The complexity statement there permits an exponential dependence on a polynomial in the number of tensors. We keep that number bounded by an absolute constant.

First, to specify an ordered list of $b$ covectors on a single space $V$, combine them into a single map $V\to k^b$ given by evaluation. On the new space mark the first basis vector $e_1$ and the shift $e_i\mapsto e_{i+1}$, $e_b\mapsto0$. An invertible map fixing the first vector and intertwining the shift fixes every basis vector. Thus this auxiliary space has forced identity comparison. For the empty list omit it. Use this construction once per original space, even if a list contains linear dependencies. A trilinear tensor with any number of marks on its three modes now uses at most ten tensors.

For a quadratic family choose matrix representatives $M_x$ linear in $x$, for instance by upper triangular convention. Denote by $\mathcal A(V)$ the space of alternating bilinear matrices. Form the enlarged label
\[
                       Y=X\oplus\mathcal A(V)
\]
and use the trilinear form
\[
        ((x,D),v,w)\longmapsto v^\trp(M_x+D)w
\]
with the two variable slots bearing the same name. Include the projection $Y\to X$ as a linear map. Denote the corresponding primed objects similarly. The requested marks are on $X,V$ and are encoded as above.

If $f,g$ is a quadratic comparison, the only possible enlargement on labels over $f$ is
\begin{equation}\label{extended}
 (x,D)\longmapsto
    (fx,\ g^{-\trp}(M_x+D)g^{-1}-M'_{fx}).
\end{equation}
The second entry is alternating by the quadratic equality and is linear in the two label components. Its restriction to $\mathcal A(V)$ is invertible by congruence, so the whole map is invertible. Conversely an isomorphism of the enlarged system has first component $f$ by the projection. Evaluation on the diagonal $v=w$ at $D=0$ yields the quadratic equality, since alternating forms vanish there. Thus the tensor-system test decides precisely the marked problem, including cases of dependent equations. The auxiliary label has dimension $m+n(n-1)/2$, and the number of additional tensors is bounded independently of $m,n,s$ and the length of the mark lists.

\subsection{A chain on the lists}
For $h=1,2,\ldots$ compute the three paired lists, without enumerating sequences. In each mode take the common kernel of its whole list. Stop when the source kernels give vanishing. This occurs by $h=s$, since the kernels are contained in the members of any minimizing vanishing tuple by Lemma~\ref{heavy}. If the polar tensor is tied in the two variable modes, we may test the independent slots first and intersect when constructing actual prescriptions. The zero case needs no query. A negative answer on an initial unmarked comparison test also permits immediate rejection.

Fix independent spanning sublists of these source lists. For tied modes choose a basis of their union in the common dual, remembering the original mode of each selected letter. Let the combined ordered list be $v_1,\ldots,v_b$. Each letter has a known target list of at most $8q^h$ possible images. There are at most the total ambient dimensions many selected letters.

Starting with an empty target prefix, try each possible target image for the next letter using the decision test above. Keep one successful choice. After all letters, invoke the prescribed quotient algorithm for the resulting maps, obtaining one actual cross comparison $c$. The query justifies existence of a completion at each step. The common kernels on the target are transported by such a completion, so they have the required vanishing. This procedure extracts a map without asking the plain tensor oracle for a map.

\subsection{Exact counts and translated determinants}
Let $G$ be the automorphism group of the source problem and let $G_i$ fix the first $i$ selected source covectors individually under inverse transpose. Thus $G=G_0$. For each $i$ determine the orbit of $v_i$ under $G_{i-1}$ by testing all possible source images with the previous marks fixed. We use the genuine source lists from the original pair, which are invariant under all source automorphisms. Write the orbit size as $b_i$. Then
\[
                   |G|=|G_b|\prod_{i=1}^b b_i .
\]
The final order is available by the quotient algorithm. If only a count is sought, all intermediate queries return bits and we need no intermediate witnesses.

For determinant images, construct one representative for each successful orbit value by the same greedy completion, retaining the prescribed prefix. The resulting representatives are a transversal for $G_i$ in $G_{i-1}$ because two elements taking $v_i$ to the same value differ by right multiplication by a member of $G_i$. By successive decomposition their union, together with $G_b$, generates $G$. Thus the determinant image is generated by the representative determinants and the known terminal determinant image. For at most three determinant coordinates we can list the image and witnesses in polynomial time in $q,N$ by multiplication, using the original maps as witnesses. Multiply by $c$ to obtain the translated image and divide the order by the image size for each nonempty fiber.

\begin{theorem}\label{oracleres}
With ordinary trilinear isomorphism decision queries the time and query count in Theorem~\ref{slicealg} are bounded by $q^{O(s)}\operatorname{poly}(N)$ for $s\ge1$. Every individual query has size polynomial in $N$. The same assertion holds with analytic rank replacing $s$, using~\cite{mz}.
\end{theorem}
\begin{proof}
There are polynomially many levels. At a level we try at most $8q^s$ letters, and a witness for each success uses another polynomial number of levels with the same choice bound. The construction of the initial lists takes $q^{O(s)}\operatorname{poly}(N)$ time. Only selected covectors are encoded in a query and the list of marks has polynomial length. The quotient and determinant costs are absorbed in the bound. This proves the theorem.
\end{proof}

For fixed $k$ this is a polynomial-time oracle procedure at logarithmic slice rank. It gives no polynomial bound in general for the determinant question of~\cite[Question 1.9]{cg}. In particular the time to traverse even one full contraction list has only been bounded in terms of the rank parameter here.

\section{A rectangular search at larger ranks}\label{rect}
For large slice rank there is another useful partition, based on a rectangular array of contractions. We present it for three tensors and then use the same array in the tied case. The result from~\cite{mp2} exploits the fact that matrix spaces of bounded rank can be made zero by restricting both inputs. One must take some care about small fields in proving that statement.

\subsection{A bound on low ranks after probing}
Let $T:X\times Y\times Z\to k$ have image dimension $a>0$ under the first contraction map $X\to Y^*\otimes Z^*$. Fix integers $d\ge l\ge1$ with $dl\ge a+2$. Choose independent uniform probes $y_i\in Y$ for $1\le i\le d$ and $z_j\in Z$ for $1\le j\le l$. Here independence is probabilistic. The selected vectors need not be linearly independent. Define
\[
        A=\bigcap_{i,j}\ker T(-,y_i,z_j).
\]
\begin{lemma}\label{probe}
Some choice of probes makes every matrix in the image of $A$ have rank strictly less than $2d$.
\end{lemma}
\begin{proof}
Fix an image matrix $M$ of rank $t\ge2d$. The row probes evaluated against $M$ give $d$ independent uniform samples from a $t$-dimensional row space. Let $u$ be the deficiency of the rank of this row array from $d$. Given the array, the probability that all columns annihilate all rows is $q^{-(d-u)l}$. For each $j\ge1$ the probability that $u\ge j$ is at most
\[
                   \genfrac{[}{]}{0pt}{}{d}{j}_q\,q^{-jt}
                   \le 4q^{-j(t-d+j)} .
\]
Here the Gaussian binomial counts $j$-subspaces of the left kernel candidates, and the event that a fixed one is in the left kernel imposes $jt$ independent equations on the uniform array. The Gaussian binomial is at most $q^{j(d-j)}$ divided by $\prod_{i=1}^j(1-q^{-i})$. That denominator exceeds $1/4$ since its first three factors at $q=2$ give $21/64$ and the remaining product is at least $1-\sum_{i\ge4}2^{-i}=7/8$.

The total miss probability for this $M$ is bounded by
\[
 \begin{aligned}
 q^{-dl}\left(1+4\sum_{j\ge1}q^{-j(t-d-l+j)}\right)
   &\le q^{-dl}\left(1+4\sum_{j\ge1}q^{-j^2}\right)\\
   &<4q^{-dl}.
 \end{aligned}
\]
For the last inequality, the first term of the sum is at most $1/2$ and for $j\ge2$ use $j^2\ge2j$. Fewer than $q^a$ nonzero matrices need to be tested. The union bound is strictly below one, giving the lemma.
\end{proof}

The proof gives a deterministic finite search using at most $q^{d\dim Y+l\dim Z}$ probe choices, testing each at cost $q^a\operatorname{poly}(N)$ by enumeration in the matrix image. If $2d$ exceeds either dimension the rank test is vacuous, which causes no problem.

\subsection{Killing a bounded-rank space over a small field}
\begin{lemma}\label{boundrank}
Let $\mathcal M\subseteq Y^*\otimes Z^*$ be a linear space with maximum rank $t$. There exist $Y_0\subseteq Y$, $Z_0\subseteq Z$ of codimension at most $tq/(q-1)$ each such that every member vanishes on $Y_0\times Z_0$.
\end{lemma}
\begin{proof}
Take a maximum-rank matrix $M$. In adapted bases it is a rectangular block matrix with $I_t$ in the first block and zeros elsewhere. For any $B\in\mathcal M$ let $u$ be its rank on the two kernels of $M$. If $u>0$, choose a nonsingular $u$-minor on that part. Adjoin the corresponding rows and columns to the first $t$ rows and columns. On the resulting square submatrix the determinant of $B+zM$ has degree exactly $t$ in $z$, because its top coefficient is the chosen minor.

At any $c\in k$ the matrix has rank at most $t$. Expanding the determinant about $c$, every term of degree below $u$ uses more than $t$ columns from the matrix at $c$, so vanishes. Thus each $c$ supplies a root of multiplicity at least $u$. Hence $qu\le t$. The same bound is immediate if $u=0$.

Restrict to the two kernels of $M$ at a cost $t$ in each dimension. The maximum rank is now at most $t/q$. Iterate until it is zero. The geometric sum of the costs is at most $tq/(q-1)$ on each side.
\end{proof}

The multiplicities in this proof avoid the inference that a polynomial vanishing on a finite field must vanish identically. That inference is invalid when $t$ is large compared with $q$. In particular one cannot simply conclude from the leading coefficient that $u=0$ in all cases.

\subsection{From a successful rectangle to disjoint branches}
Fix one successful source rectangle from Lemma~\ref{probe}. Keep its ordered array of $dl$ covectors on $X$. Enumerate all target rectangles of the same sizes, retaining their ordered covector arrays. Deduplicate equal arrays, test equality of linear relations with the source array and test the same residual rank bound after restricting the first slot to the common kernel $A'$.

Each retained target array gives exactly one comparison of the quotients by $A,A'$ by the covector argument of Section~\ref{pin3}. We do not prescribe images of individual $y_i,z_j$. A comparison carries the fixed source array to an enumerated array because we could have used the transformed probes. It determines the resulting ordered covectors uniquely regardless of how many probes realize them. This observation makes the partition disjoint.

Now restrict the first slot to $A$. By Lemma~\ref{boundrank} there are two subspaces $Y_0,Z_0$ with total codimension at most $8d$ and $T(A,Y_0,Z_0)=0$. Enlarge these last two spaces, keeping $A$ fixed, until neither can be enlarged. For the tensor restricted to $A\times Y\times Z$ the contractions of $A,Z_0$ span $Y_0^\perp$, and the contractions of $A,Y_0$ span $Z_0^\perp$. Lemma~\ref{heavy} applies with $h=8d$ to these two output modes. Use the paired lists for the source and target restrictions. We can therefore find a sequence of at most $8d$ letters in these two modes alone producing a vanishing pair on the source. Try all lengths through this bound and stop with one success. The search needs no explicit identification of a maximum-rank member.

For this fixed sequence enumerate the target letters as in Section~\ref{branch}. Check vanishing and solve by the prescribed quotient algorithm, keeping the first quotient map from the array. In the tied case intersect the two variable kernels and check all their joint relations as before. Vanishing on $A$ and the intersection holds automatically on the source and is checked on the target. The actual polar comparison restricts to a comparison involving $A,A'$ and so transports the paired lists. Each branch solution has exactly its advertised images on the chosen letters. The sequence chosen on the source may depend on the target array since the common thresholds can depend on both tensors. This does not cause any overlap between distinct arrays.

\begin{theorem}\label{rectth}
For two quadratic families on $n$ variables with polar image dimension $r>0$, counts and witnesses, including separate simultaneous determinant data for label and variable maps, can be obtained in time
\[
           q^{O(\min\{s^2,r^2,n\sqrt r\})}\operatorname{poly}(N).
\]
For independent trilinear comparisons write $a\le b\le c$ for the dimensions after quotienting each contraction kernel. For a nonzero tensor the corresponding bound with all three determinants is
\[
           q^{O(\min\{s^2,a^2,\sqrt{abc}\})}\operatorname{poly}(N).
\]
\end{theorem}
\begin{proof}
For the quadratic problem set $a=r$ and take $d=l=\lceil\sqrt{r+2}\rceil$. The rectangle and rank tests cost $q^{O(n\sqrt r+r)}\operatorname{poly}(N)$. Per target array the remaining list and branch cost is $q^{O(d^2)}\operatorname{poly}(N)$. Since $r\le n^2$, these costs have exponent $O(n\sqrt r)$. To get $O(r^2)$ enumerate the label quotient by the entire polar kernel and take $W=V$ in Theorem~\ref{pinned}. For $O(s^2)$ use Theorem~\ref{slicealg}.

For the trilinear case the contraction kernel of each mode is transported by any comparison. Mismatched dimensions imply rejection. On the resulting quotients the tensor is concise, meaning each contraction map is injective. A comparison there lifts independently in each mode by an arbitrary automorphism between the kernels and a free shear from the quotient into the target kernel. For a kernel of dimension $j$ and quotient of dimension $u$ this contributes
\[
                        |\GL_j(k)|q^{ju}
\]
choices. If $j>0$ these choices give each determinant equally often, after adjusting for bases. If $j=0$ the quotient determinant and the chosen bases determine the value. This supplies witnesses and counts with the necessary multiplicities. Restricting to complements and pulling back from the quotient prove equality of the two slice ranks.

Now $c\le ab$ by injection into the space of $a$-by-$b$ matrices. Put
\[
 d=\left\lceil\sqrt{(a+2)c/b}\right\rceil,\qquad
 l=\left\lceil\sqrt{(a+2)b/c}\right\rceil .
\]
We have $d\ge l$, $dl\ge a+2$ and $bd+cl=O(\sqrt{abc})$ since $b,c\le\sqrt{abc}$. The term $q^a$ for testing ranks fits as well. Finally $d^2=O(ac/b)=O(\sqrt{abc})$ since $ac\le a^2 b\le b^3$. The list and branch work therefore fits the bound. For exponent $a^2$, prescribe the entire first map, leaving the other two spaces as the full subspaces of the vanishing triple. The third option follows from Theorem~\ref{slicealg}. If $s$ is unknown, interleave the applicable algorithms step by step and use the first completed result. A polynomial simulation overhead changes only the constants in the big-O exponents.
\end{proof}

\subsection{Consequences for tables of groups}
In Section~11 the rank parameter $r$ equals the binary dimension of the commutator subgroup. Take $s$ to be the ordinary slice rank of the commutator tensor and $h=\binom{n+1}{2}-m$. For nonabelian groups in that section, after polynomial preprocessing of their tables the comparison stage has time
\[
     2^{O(\min\{s^2,r^2,n\sqrt r,h^2\})}\operatorname{poly}(n+m).
\]
The $h$ bound comes from Section~\ref{spaces}. Counts of abstract isomorphisms use the factor $2^{mn}$. One may output the images of the chosen generators at this stage and expand to a map of the entire table in polynomial table time. Zero commutator tensor is covered by the direct calculation in Section~\ref{branch}.

The slice bound in particular is polynomial in the group order for $s=O(\sqrt{\log |G|})$ without a bound of the same size on $r$. We emphasize the distinction between the comparison stage and arbitrary multiplication-table algorithms. Zhang, Wang and Zhuang~\cite{zww} discuss consequences of a proposed general polynomial-time table algorithm of Qiao and Zhang. Our argument is independent of that proposal. The parameters here also make sense on compressed quadratic data for which the group table need never be written.

\section{Lifting through ordinary radical powers}\label{alternative}
We give a second proof of the algebraic lifting result. It is based on the successive defect method of~\cite{mp3}. This approach identifies exactly when a given symplectic factor first becomes orthogonal. It uses the quotients $R/J^i$ themselves, which may be convenient when those quotients have been computed for other purposes.

Throughout Sections~\ref{alternative}--\ref{solveordinary}, let $R$ be an augmented algebra with linear involution as in Theorem~\ref{liftmain} and assume
\begin{equation}\label{assalt}
           x^*x-\eps(x)^2 1\in\Alt(R)\qquad(x\in R).
\end{equation}
For the cross equation we may start with any self-adjoint unit $D$ of augmentation one. One preliminary test reduces this generality to the hypotheses used earlier. If $y^*Dy=1$ and $\eps(y)=1$, then $D=(y^{-1})^*y^{-1}$, so $D-1\in\Alt(R)$ by~\eqref{assalt}. Reject when this fails. All the following computations remain valid over varying binary extension fields.

\subsection{A refinement that lifts without obstruction}
Use the semisimple algebra $\bar R=R/J$ of~\eqref{wed}. For each orbit of simple factors other than the augmentation orbit, lift its central identity to a self-adjoint idempotent $u$ by the powering procedure of Lemma~\ref{idem}. We work with one orbit at a time and do not require different choices of $u$ to commute. Put $S=uRu$ with identity $u$ and $I=uJu$. We have $\eps(u)=0$ so~\eqref{assalt} yields
\[
                       w+w^*=u
\]
for some $w\in S$, by cutting a solution on both sides with $u$. Put $\bar S=S/I$.

On an exchanged pair we may arrange $\bar w=(1,0)$, since this element has the prescribed sum with its adjoint. The difference from the initial choice is symmetric and every symmetric element in the pair is a symmetrization. Change $w$ by a lift of that symmetrization in the form $z+z^*$. This does not change $w+w^*$. In the Hermitian case use the same argument to arrange that $\bar w$ is a central element of relative trace one. Every residual isometry in these two cases preserves $\bar w$ by congruence.

On a symplectic factor with alternating pairing $B$, take the particular refinement
\[
                        Q(v)=B(v,\bar w v).
\]
Its polar is $B$. The residual isometries preserving $\bar w$ modulo $\Alt(\bar S)$ are exactly those preserving $Q$ by the diagonal criterion used in Section~\ref{first}. The same $Q$ will be used at every depth. It need not be enumerated among several candidates.

\begin{lemma}\label{fullorth}
Every residual isometry preserving $\bar w$ modulo $\Alt(\bar S)$ lifts to an exact unitary on $S$. Extended by $1-u$ it has augmentation one and acts trivially on all other residual factors.
\end{lemma}
\begin{proof}
Start with any unit lift $y\in S$. Write
\[
                  y^* w y=w+c+a,\qquad
                  c\in\Alt(S),\quad a\in I
\]
by lifting a symmetrization witness. Suppose $a\in I^j$ at some step. Replace $y$ by $y(u+a)$. The congruence of $c$ remains a symmetrization. Working modulo $I^{2j}$, the excess terms apart from it and $w$ are
\[
             a+a^*w+w a=a^*w+w^*a.
\]
This is again a symmetrization. Thus we can replace $a$ by an element of $I^{2j}$, updating $c$ along the way. After finitely many steps $a=0$. Add the adjoint of the resulting equality to itself. The symmetrization term cancels and $y^*u y=u$, as required. The extension to $R$ has no cross terms since $y$ belongs to the corner.
\end{proof}

This argument gives actual lifts of a fixed orthogonal subgroup even when the entire symplectic group will later turn out to lift. It also supplies an independent check of the vanishing argument in Lemma~\ref{few}. The point there was that just one symplectic transvection lies in the indicated orthogonal subgroup.

\subsection{The defect of one extension}
Write $R_i=R/J^i$, let $G_i$ be the augmentation-one unitary group of $R_i$, and write $H_i$ for its image on $\bar R$. Denote its kernel on $\bar R$ by $N_i$. These groups are local to this proof. At $i=1$, $N_1$ is trivial and $H_1$ is obtained by the residual form comparison before imposing any quadratic conditions. The augmentation component is fixed to one.

For a single step put $I=J^i/J^{i+1}$ inside $R_{i+1}$. It has square zero and is annihilated on both sides by $J$. In particular it is a bimodule for $\bar R$. Set
\[
               C=\{a\in I:a=a^*\}/\{a+a^*:a\in I\}.
\]
For $g\in G_i$ lift to any $y\in R_{i+1}$ and let $\eta(g)$ be the class in $C$ of $y^*y-1$. Another lift is $y(1+a)$, $a\in I$. Its error changes by exactly $a+a^*$, so this class is well defined. Its vanishing is equivalent to liftability, and the lifts on success form a coset of $1+\Sym(I)$, where $\Sym(I)$ is the symmetric subspace.

Use on $C$ the left action
\[
                    g\cdot c=(\bar g^{-1})^*c\,\bar g^{-1}.
\]
Products in this formula are bimodule operations. The action factors through $H_i$. It preserves both the numerator and denominator defining $C$. Expanding the error of a product gives
\begin{equation}\label{defprod}
                  \eta(gh)=h^{-1}\cdot\eta(g)+\eta(h).
\end{equation}
In particular $\eta$ is additive on $N_i$. Its image $L_i=\eta(N_i)$ is a binary subspace invariant under $H_i$. For if $n\in N_i$, equation~\eqref{defprod} applied twice gives $\eta(gng^{-1})=g\cdot\eta(n)$.

The function
\begin{equation}\label{crossed}
 d_i:H_i\longrightarrow C/L_i,\qquad
 d_i(\bar g)=\eta(g^{-1})+L_i
\end{equation}
is well defined. Changing the lift of $\bar g$ in $G_i$ changes its class by an element of $L_i$. It is a crossed homomorphism, meaning
\[
                   d_i(ab)=d_i(a)+a\cdot d_i(b).
\]
Its zero set is $H_{i+1}$. Indeed one can first adjust the inverse by a member of $N_i$ to remove an error class in $L_i$, and then use an element of $1+I$ to remove the raw error. Conversely an exact lift of the inverse has zero error. The distinction between $L_i$ and the entire space $C$ prevents one arbitrary choice of earlier lift from obstructing a comparison that has some other valid lift.

\subsection{Maintaining the kernel}
It is important to compute $L_i$ without enumerating $N_i$. Maintain a list $s_1,\ldots,s_h$ with a descending chain
\[
   N_i=N^{(1)}\supset N^{(2)}\supset\cdots\supset
         N^{(h+1)}=1
\]
whose successive indices are two and where $s_j\in N^{(j)}\setminus N^{(j+1)}$. Thus every member has a unique expression $s_1^{a_1}\cdots s_h^{a_h}$ with $a_j\in\F_2$. Start with the empty list. The binary span of the $\eta(s_j)$ is exactly $L_i$.

Compute a basis of relations among these values in row echelon form with earliest nonzero positions as pivots. For each row form the ordered word and lift the word to $G_{i+1}$ using the linear correction in $I$. Append $1+a$ for a binary basis of $\Sym(I)$. This yields the next list. To justify the chain, first intersect the old chain with $\ker(\eta|_{N_i})$. A nonzero word in this kernel has a vector of exponents in the relation space. Its earliest nonzero position is a pivot. Conversely each pivot row realizes that position. Thus exactly the pivot positions have index two in the intersected chain. Multiplying by the inverse of its pivot word moves a member down to the next term because the index-two quotient has a single nonidentity element. Lift the intersected chain by inverse image in $N_{i+1}$ and refine the last additive kernel by its binary basis. This proves the asserted list property and the order recursion
\begin{equation}\label{ordstep}
     |N_{i+1}|=|N_i|\,2^{\dim_{\F_2}\Sym(I)-\dim_{\F_2}L_i}.
\end{equation}
The dimension difference at a single stage need not be interpreted as a new free parameter count without the factor $|N_i|$. Some earlier choices may have been excluded.

To evaluate $d_i$ on any specified element of $H_i$, start at the residue and lift its inverse in succession using the stored lists for earlier stages. At each stage find an ordered word canceling its defect, then remove the remaining symmetrization. This makes one pass through the earlier stages. It does not recursively rebuild the groups or the character lists. All lists have length at most $\dim_{\F_2}J$, since $N_i$ is contained in the image of $1+J$.

\section{The modules and crossed homomorphisms}\label{modules}
We now determine the possible zero sets of~\eqref{crossed}. At the beginning of the induction the residual group is the full product described in Section~\ref{alternative}. Suppose at level $i$ the exchanged and Hermitian groups are unchanged, and each originally symplectic factor is either still the full symplectic group or the orthogonal group of its fixed refinement from Lemma~\ref{fullorth}. Call a still full factor active. A coincidence of these two groups can be regarded as an orthogonal factor. We claim the same description at the next level, with possibly fewer active factors.

\subsection{The representation on the symmetric quotient}
Restrict to the product of the active groups. As a binary representation, $C/L_i$ is a direct sum of trivial modules and of copies of the natural modules of individual active groups, viewed by restriction of scalars. We prove this without an algorithm for constructing that decomposition.

First consider $C$ itself. With the central factor idempotents $e_j$ of $\bar R$, write
\[
                       I=\bigoplus_{j,l}e_j I e_l .
\]
Adjunction sends a summand to the one with indices $l^*,j^*$, using the permutation of factors. Two distinct exchanged summands contribute zero, since every symmetric pair is the sum of its first member and the adjoint of that member. A summand involving a fixed active factor can therefore contribute only on its own diagonal. The remaining summands are trivial under the active product.

Take such a diagonal bimodule $M$ for $A=\Mat_n(E)$ with its $E$-linear symplectic involution. The two central actions of $E$ on $M$ can differ. Decompose $M$ into the summands on which right multiplication by $a$ is left multiplication by $\alpha(a)$ for an automorphism $\alpha$ of $E/k$. Indeed, after choosing a field generator, its right operator is annihilated by a separable polynomial splitting over the left copy of $E$. Its eigenspaces give the asserted decomposition, and the relation for the generator implies the relation for all elements.

The adjoint sends the $\alpha$-summand to the $\alpha^{-1}$-summand. Paired distinct summands give zero as above. For a nonidentity $\alpha$ of order two choose $b$ with $b+\alpha(b)=1$. Every symmetric $x$ there is $b x+(b x)^*$, so again its class vanishes.

In the remaining central bimodule take $P$ to be the elements commuting with the matrix units. Multiplication gives an isomorphism
\[
                   A\otimes_E P\ \simeq\ M_{\mathrm{id}} .
\]
For example the corner $e_{11} M_{\mathrm{id}} e_{11}$ identifies with $P$ via $z\mapsto\sum_j e_{j1}z e_{1j}$, with inverse cutting by $e_{11}$. The matrix units identify every other corner with this one. The commutant of the units is also the commutant of $A$, by centrality. Thus $P$ is preserved by adjunction and the induced operation on the tensor product acts by the two involutions.

On $P$ choose a basis of fixed singletons and exchanged pairs. To see existence, the square of $*-1$ is zero, so all Jordan blocks have size one or two. For a size-two block one may choose a nonfixed vector and its image under $*$ as a basis. Exchanged pairs contribute nothing to the symmetric quotient. Each singleton contributes one copy of $\Sym(A)/\Alt(A)$.

Under the alternating pairing $B$ this last quotient identifies additively with the natural space $V$ by associating to the class of $a$ the vector $z_a$ such that
\[
                       B(z_a,v)^2=B(v,av).
\]
The right side has zero polar since $a$ is self-adjoint. It is therefore the square of a unique linear functional, and $B$ is nonsingular. Every functional occurs by prescribing the diagonal in the matrix calculation of Section~\ref{first}. The kernel is exactly $\Alt(A)$. Moreover replacement by $(g^{-1})^*a g^{-1}$ takes $z_a$ to $g z_a$, by evaluating at $g^{-1}v$. This proves the asserted decomposition for $C$.

Each nontrivial natural summand is simple even over $\F_2$, since the acting group is transitive on nonzero vectors. The image in a quotient of each simple summand is zero or a simple module of the same type. Their sum is the whole quotient, and one can take a direct subcollection by successively adding summands with zero intersection with the preceding span. This proves the assertion for $C/L_i$ without requiring $L_i$ to be $k$-linear.

\subsection{A single symplectic factor}
Let $S=\Sp(V,B)$ over a finite binary extension $E$, $V\ne0$, and let $Q$ be a refinement with polar $B$. Define $d_Q:S\to V$ by
\begin{equation}\label{dq}
               B(d_Q(g),x)^2=Q(g^{-1}x)+Q(x).
\end{equation}
The right side has zero polar, as required. Substitution shows that $d_Q(gh)=d_Q(g)+g d_Q(h)$, with zero set the isometry group $\mathrm O(Q)$. Write $\tau_v(x)=x+B(x,v)v$ for $v\ne0$. Then
\begin{equation}\label{dt}
                     d_Q(\tau_v)=\sqrt{1+Q(v)}\,v.
\end{equation}

\begin{lemma}\label{uniqcross}
Every crossed homomorphism $f:S\to V$ for the natural action vanishing on $\mathrm O(Q)$ equals $\lambda d_Q$ for some $\lambda\in E$. Every ordinary homomorphism to an additive group vanishing on $\mathrm O(Q)$ is zero.
\end{lemma}
\begin{proof}
The last assertion follows as in Lemma~\ref{few}. All nonidentity transvections are conjugate and one of them lies in the orthogonal subgroup. For the first assertion use the identity $\tau_v^2=1$ to see that $B(f(\tau_v),v)=0$. If $w$ is perpendicular to $v$ and independent of it, commuting the two transvections gives
\[
        B(f(\tau_v),w)w=B(f(\tau_w),v)v .
\]
Both coefficients vanish. Thus $f(\tau_v)$ is perpendicular to $v^\perp$ and $f(\tau_v)=c_v v$. This holds in dimension two as well. The scalar is zero for unit vectors by the hypothesis. Conjugation by an element of $\mathrm O(Q)$ preserves $c_v$, because $f$ vanishes on that subgroup.

Apply the crossed rule to $\tau_w\tau_v\tau_w=\tau_{v+B(v,w)w}$. Writing $t=B(v,w)$ and expanding the three terms yields
\begin{equation}\label{crel}
                  c_{v+tw}=c_v+t c_w.
\end{equation}
Indeed the vector expression is $c_w w+c_v(v+tw)+c_w\tau_w(w+tv)$, which is $(c_v+t c_w)(v+tw)$.

Suppose first that $Q$ has a nonzero singular vector $w$. The group $\mathrm O(Q)$ is transitive on the nonzero singular vectors, by extending to hyperbolic pairs and identifying the complements by the type calculation of Section~\ref{classical}. For a fixed nonzero length, transitivity for $|E|>2$ follows by rescaling to length one and the symmetry argument of Section~\ref{extra}. Over $\F_2$ the only nonzero length is one and all its coefficients vanish already. Thus $c_v$ depends only on the length.

For any $t\ne0$ choose $v$ with $B(v,w)=t$ and $Q(v)=1$. Having imposed the pairing, addition of a multiple of $w$ adjusts the length by an arbitrary amount. Now $Q(v+tw)=1+t^2$ and~\eqref{crel} gives $c_{v+tw}=t c_w$. These lengths cover all values except one. Including the prescribed zero coefficient at length one, we obtain $c_v=c_w\sqrt{1+Q(v)}$ on all nonzero vectors. Equation~\eqref{dt} and generation give the assertion.

The remaining case is the anisotropic plane. Over $\F_2$ every nonzero vector is a unit and the claim follows. Otherwise choose a symplectic basis $e_1,e_2$ and the diagonal subgroup $T$ of matrices $\operatorname{diag}(a,a^{-1})$. Its order is odd. Put $z=\sum_{h\in T}f(h)$. For $t\in T$ the crossed rule gives $z=f(t)+tz$ by permuting the sum. Thus
\[
                      f_0(g)=f(g)+z+gz
\]
vanishes on $T$. It vanishes also on the basis swap $s$. Indeed $sT=Ts$, so $f_0(s)$ is fixed by $T$, whose fixed space is zero because $|E|>2$. The same transvection calculation, using only the crossed rule, gives $f_0(\tau_v)=c'_v v$. Conjugation by $T$ and $s$ shows that the coefficients on all nonzero coordinate-axis vectors are equal to some $\lambda$.

Take $Q_0(x,y)=xy$. Equation~\eqref{dt} gives coefficient one on these axes for $d_{Q_0}$. The corresponding transvections generate $S$, since they include all upper and lower elementary additions and $S=\mathrm{SL}_2(E)$ by the alternating determinant identity. Hence $f_0=\lambda d_{Q_0}$. The difference $Q+Q_0$ is the square of $B(u,-)$ for some $u$. By~\eqref{dq}, $d_Q(g)+d_{Q_0}(g)=u+gu$. We conclude that $f(g)+\lambda d_Q(g)=u'+gu'$ for a fixed $u'$. The left side vanishes on $\mathrm O(Q)$. This group fixes no nonzero vector, since every nonzero direction can be scaled to a unit by anisotropy and its symmetry belongs to the group. Therefore $u'=0$, completing the proof.
\end{proof}

\subsection{Separating several factors}
In~\eqref{crossed} the map $d_i$ vanishes on all inactive factors and on the chosen orthogonal subgroup of each active one by Lemma~\ref{fullorth}. Use the decomposition of $C/L_i$ above. On a component on which an active factor acts trivially the restriction is an ordinary homomorphism and vanishes by Lemma~\ref{uniqcross}. On its own natural components it is a scalar multiple of $d_Q$. Different active factors act trivially on each other's natural summands. Expanding a product by the crossed rule therefore yields
\begin{equation}\label{decomp}
                 d_i(g)=\sum_j F_j d_{Q_j}(g_j),
\end{equation}
where $j$ ranges over active factors. Each binary linear $F_j:V_j\to C/L_i$ is zero or injective, because at least one nonzero scalar multiple suffices for injectivity. Their nonzero images are in direct sum. If $d_{Q_j}$ is identically zero we use $F_j=0$.

It follows that the kernel is precisely the product obtained by switching to the indicated orthogonal subgroup on every active factor with nonzero $F_j$. This proves the induction in the description of $H_i$. In particular two symplectic factors can never lose their independent liftability through a relation between their two natural modules. This conclusion uses the module structure of the square-zero extension. It would be false as an assertion about the kernel of an arbitrary homomorphism on a direct product.

\section{Solving the ordinary defect equations}\label{solveordinary}
The module decomposition was used to prove existence of~\eqref{decomp}. Here we compute the required maps in the original coordinates. All costs are polynomial in the binary description of the input algebra.

\subsection{Recognizing the coefficients by evaluations}
Fix an active factor $S$ with refinement $Q$. If it is the anisotropic plane over $\F_2$ then $d_Q=0$ by~\eqref{dt}. Otherwise choose a transvection $h$ such that $w=d_Q(h)\ne0$. In the isotropic case use a nonzero singular vector. In an anisotropic plane over a larger field choose a unit and scale to a length different from one. For each element $v$ of a binary basis of $V$ take $a\in S$ with $aw=v$ using the explicit transvections in the proof of Lemma~\ref{few}. Then
\[
     d_Q(ah)+d_Q(a)=v,\qquad
                 F_j(v)=d_i(ah)+d_i(a)
\]
with both arguments supported in that factor. The second identity follows from~\eqref{decomp}. This computes $F_j$ by a polynomial number of ordinary defect evaluations. In particular the different simple summands need not be separated by a representation algorithm.

Given a target $c\in C/L_i$, solve
\[
                  \sum_{j:F_j\ne0}F_j(v_j)=c
\]
by binary linear algebra. If possible the displayed vectors are unique by directness. In each of these factors seek an element $g_j$ satisfying
\begin{equation}\label{vtest}
        Q_j(g_j^{-1}x)=Q_j(x)+B_j(v_j,x)^2 .
\end{equation}
This is exactly the comparison of two nonsingular quadratic forms with the same polar. Section~\ref{classical} decides it and supplies the isometry when possible. Its polar equation puts the answer in the symplectic group. Take identities on factors with zero $F_j$. This solves the crossed equation. The last form test cannot simply be dropped. An arbitrary vector in a natural module need not be in the image of $d_Q$.

\begin{example}
For $E=\F_2$ and $Q(x,y)=xy$, the three vectors $0,(1,0),(0,1)$ give refinements isometric to $Q$. The fourth vector gives $xy+x^2+y^2$, the other type. The three-element image of $d_Q$ is not a binary subspace. Equation~\eqref{decomp} allows linear operations on possible targets, but only~\eqref{vtest} tests actual realization by a group element.
\end{example}

\subsection{Changing earlier lifts without restarting}
Suppose a cross comparison $x^*Dx=1$ has been obtained in $R_i$. Lift $x$ arbitrarily to $R_{i+1}$ and put $c$ equal to the class of $x^*D x-1$ in $C/L_i$. Any solution in $R_{i+1}$ must have the form $x y^{-1}$ where $y$ reduces to an element of $G_i$. Substitution gives the exact condition
\[
                          y^*y=x^*D x .
\]
Necessity of $d_i(\bar y^{-1})=c$ follows from~\eqref{crossed}. Conversely given a successful argument of $d_i$, lift its inverse to $G_i$ by the stored procedure and lift that element arbitrarily to $R_{i+1}$. Its defect agrees with the desired one modulo $L_i$. Multiply on the right by a lift of a member of $N_i$ whose error supplies the difference in $C$. This works by~\eqref{defprod} since $N_i$ acts trivially. Finally correct the raw error discrepancy, now a symmetrization in $I$, by a linear factor $1+a$. The result gives the required $y$, and $x y^{-1}$ is the new comparison.

This procedure may change the chosen comparison even at lower levels. At every step it considers the entire set of possible comparisons over the previous quotient by working with its automorphism group. Thus an arbitrary successful earlier choice cannot rule out a feasible full solution.

\begin{theorem}\label{ordinary}
With~\eqref{assalt} the products $H_i$ on $\bar R$, the orders of $G_i$ and generators of $N_i$ can be computed in deterministic polynomial time for all $i$ through the nilpotence index. Each original symplectic factor changes at most once, to the orthogonal group of the fixed refinement, and every member of the computed product can be lifted. The algorithm also solves the cross equation for a self-adjoint unit $D$ of augmentation one and gives its exact number of solutions.
\end{theorem}
\begin{proof}
Solve the initial comparison by residual algebra decomposition and the classical algorithms. In particular a fixed symplectic form stays alternating after the change by $\bar D$ because $D-1$ is a symmetrization. Initialize $N_1=1$. At every stage compute the linear system for $C$, the values on the kernel list and its next list as in Section~\ref{alternative}. Compute~\eqref{decomp} and switch precisely the indicated factors by Section~\ref{modules}. Use~\eqref{ordstep} and the classical orders for $|G_i|=|N_i||H_i|$. The preceding paragraphs lift any successful cross comparison or establish failure for the whole pair. On success the count at the final level is the final group order.

There are at most $\dim_k R$ levels. All linear systems use subquotients of spaces of polynomial binary dimension. Lists of kernel generators are bounded by $\dim_{\F_2}J$, and the number of basis evaluations in each active factor is linear in the binary dimension of its natural module. Each evaluation uses the already stored corrections at earlier levels. Neither enumeration of the field nor a branching recursion through possible earlier lifts occurs.
\end{proof}

\subsection{Comparing the two filtrations}
For the same input the two proofs give a useful identity. Let $m$ be a nilpotence bound with $J^m=0$, and write $I_i=J^i/J^{i+1}$. Then
\[
 \sum_{j=1}^{m-1}\dim_{\F_2}P_j=
       \sum_{i=1}^{m-1}
       \big(\dim_{\F_2}\Sym(I_i)-\dim_{\F_2}L_i\big).
\]
Indeed both sides are the binary logarithm of the order of the kernel on the residue. On the left we use the exact unitary group filtered by congruence subgroups. On the right we follow the groups of the successive quotient algebras. A solution at an intermediate quotient may be lost at a later step. There is no assertion that the individual summands in these two expressions agree.

For the example $R=k[t]/(t^3)$ with $t^*=t+t^2$, take $D=1$. At level two every $1+ut$ is unitary, giving $s$ binary parameters. The next $I_2$ has binary dimension $s$, with trivial adjoint. The defect of $1+ut$ is $(u^2+u)t^2$ and has rank $s-1$. Thus the right-hand summands are $s$ and $1$. In the exact group, $u$ must be binary, while the last coefficient is arbitrary in $k$. The left-hand summands are $1$ and $s$. This gives a concrete reason to specify which kernel is counted at a given level.

\section{Singular forms and scalar extension}\label{singular}
We give closed formulas for a single possibly singular form. Besides checking the count returned by the general method, they describe the behavior after extension of the coefficient field. Write $V$ for the underlying space, $P$ for the quadratic form and $B$ for its polar. Put $R=\rad B$, $r=\dim R$ and $\dim V=2l+r$. In this section $R$ denotes a subspace, not an endomorphism algebra.

\subsection{Two kinds of radical}
Choose a complement $U$ to $R$. The restriction of $B$ to $U$ is nonsingular, since a vector in its radical is perpendicular to the complement and also to $R$. Thus
\begin{equation}\label{sing}
          P(u+x)=Q(u)+\lambda(x)^2
               \quad (u\in U,\ x\in R),
\end{equation}
where $Q$ has nonsingular polar and $\lambda$ is a uniquely determined linear functional on $R$. Indeed $P|_R$ has zero polar, so the functional is obtained by taking square roots of the values in any basis. Put $R_0=\ker\lambda$, the subspace of the polar radical on which $P$ also vanishes.

Every isometry preserves the two radical spaces in this order. In the decomposition~\eqref{sing} write it as
\[
           (u,x)\longmapsto(Au,Cu+Dx).
\]
Preservation of the bilinear pairing says $A\in\Sp(U,B)$. The remaining equations are
\begin{equation}\label{singcond}
          \lambda D=\lambda,\qquad
            (\lambda C u)^2=Q(Au)+Q(u).
\end{equation}
In the second equation the right side always has zero polar. These conditions with invertible $D$ are also sufficient.

\begin{proposition}\label{singlecounts}
If $\lambda=0$ the isometry group has order
\[
          |\mathrm O(Q)|\,|\GL_r(k)|\,q^{2lr}.
\]
Its determinant image is trivial for $r=0$ and all of $k^\times$ for $r>0$. If $\lambda\ne0$ the corresponding order is
\[
       |\Sp_{2l}(k)|\,|\GL_{r-1}(k)|\,q^{(2l+1)(r-1)}.
\]
Its determinant image is trivial for $r=1$ and all of $k^\times$ for $r>1$. In either case all nonempty determinant fibers have equal size.
\end{proposition}
\begin{proof}
When $\lambda=0$, $A$ is orthogonal, $D$ is arbitrary invertible and $C$ arbitrary. Otherwise choose $e\in R$ with $\lambda(e)=1$. An allowed $D$ sends $e$ to $e+x_0$ for arbitrary $x_0\in R_0$, and induces any invertible transformation on $R_0$. For every $A$ the second equation of~\eqref{singcond} prescribes one linear map $\lambda C$. The free choices lift it by arbitrary maps $U\to R_0$. Multiplying gives the displayed order. In both cases $\det A=1$, so a positive-dimensional $R_0$ is the precise source of a free determinant. Equal fibers follow by multiplication in the group.
\end{proof}

For a cross comparison first match the dimensions of the two radicals. In the zero-functional case $Q$ descends to $V/R$, so its type must also agree. In the nonzero-functional case match the two functionals using bases beginning with $e$ and identify the polar spaces by symplectic bases. The difference of the two $Q$ terms is a square and can be absorbed by $C$. Thus there is one class for these dimensions in that case. In particular the type of an arbitrary chosen complement is then not an invariant of $P$.

\begin{example}
On $k^3$ compare
\[
                    xy+z^2,\qquad
           x^2+xy+\nu y^2+z^2
\]
where $\Tr_{k/\F_2}\nu=1$. The complements $z=0$ have different type. Substituting $z+x+\sqrt\nu\,y$ for $z$ in the second gives the first. Each automorphism group has order $q(q^2-1)$ and its determinant is always one. Appending an unused fourth coordinate multiplies the order by $q^3(q-1)$ and changes the determinant image to all of $k^\times$.
\end{example}

\subsection{A section of the quotient map}
For the nonzero-functional case, after fixing $e$ define $\ell_A$ by
\[
                   \ell_A(u)^2=Q(Au)+Q(u).
\]
The formula
\[
                s_A(u,x)=(Au,x+\ell_A(u)e)
\]
defines a group section of the projection onto $\Sp(U,B)$. Indeed
$\ell_{AB}(u)=\ell_A(Bu)+\ell_B(u)$ by squaring and using injectivity of Frobenius, with $B$ here a transformation in the product $AB$. The kernel on the symplectic quotient and on $R_0$ consists of transformations
\[
          (u,x)\longmapsto
              (u,x+C_0u+\lambda(x)x_0)
\]
for $C_0:U\to R_0$ and $x_0\in R_0$. It is an additive group because $\lambda$ vanishes on its translation terms. Extending a map of $R_0$ by the identity on $U$ and $e$ commutes with the displayed section. Hence the entire isometry group in this case is a semidirect product with quotient
\[
                     \Sp(U,B)\times\GL(R_0)
\]
and additive kernel $\Hom(U,R_0)\oplus R_0$. This explicit structure explains why the symplectic factor survives in full in one singular case, while a nonsingular form imposes an orthogonal condition. In Section~\ref{modules} the crossed map attached to a refinement measured the same change of a quadratic function by a square.

\subsection{Extension degrees for a single comparison}
Let $k_e$ be the extension of degree $e$ of $k$. Dimensions of $R,R_0$ are unchanged by extension, by matrix rank and the description of $\lambda$. With $\lambda\ne0$ there are no further comparison obstructions. With $\lambda=0$ the hyperbolic planes stay hyperbolic. For a residual anisotropic plane with parameter $\nu$ of absolute trace one,
\[
          \Tr_{k_e/\F_2}(\nu)
                 = e\,\Tr_{k/\F_2}(\nu)
                 \quad\text{in }\F_2.
\]
Thus a pair of different types with matching radical data becomes isometric precisely at the even extension degrees. This conclusion is for unrestricted isometries.

One can impose a fixed determinant in the same calculation. If $R_0$ is positive dimensional, each successful comparison can be adjusted over its field of definition to any prescribed nonzero determinant. Otherwise the determinant on a successful comparison is constant. In the nonsingular case the polar comparison $A^\trp B'A=B$ forces
\[
                     (\det A)^2=\det(B)/\det(B').
\]
The square root already belongs to $k$. If $\dim R=1$ and $\lambda\ne0$, the map on the radical is forced by the two functionals and the map on the quotient has determinant given by the same rule, after making the chosen basis changes. These data give the determinant even before an isometry has been found. So the additional fixed determinant can delete all successful degrees but cannot create a further period here.

\subsection{Why tuples with constraints can have longer periods}
For prescribed determinants on several auxiliary spaces the extension behavior can be quite different. Consider again the line with $d$ coordinate inclusions into a $d$-space and prescribe determinant $a\in k^\times$ on that space. Over $k_e$ a solution exists precisely if
\begin{equation}\label{period}
               \operatorname{ord}(a)
                 \mid \frac{q^e-1}{\gcd(d,q^e-1)}.
\end{equation}
This is the cyclic power criterion of Section~\ref{detthmsec}. For each odd prime $\ell$ dividing $\operatorname{ord}(a)$ write $v_\ell$ for its valuation and put
\[
  b_\ell=\max\{0,v_\ell(d)+v_\ell(\operatorname{ord}(a))
                               -v_\ell(q-1)\}.
\]
Then the successful degrees are exactly the multiples of $\prod_\ell\ell^{b_\ell}$ over these primes. Indeed for $\ell\mid q-1$ odd,
\[
                v_\ell(q^e-1)=v_\ell(q-1)+v_\ell(e).
\]
For a factor of $e$ prime to $\ell$, factor the power difference and observe that the geometric sum is a unit modulo $\ell$. For a factor $\ell$, expand $(1+y)^\ell-1$ at $y$ divisible by $\ell$. The term $\ell y$ has strictly smaller valuation than every other term since $\ell$ is odd. Iteration gives the formula. Substitution into~\eqref{period} proves the assertion, because a positive required valuation survives division by the gcd exactly when the undivided valuation is at least the sum of the two required ones.

For $k=\F_4$ and $a$ of order three, taking $d=3^j$ forces precisely the multiples of $3^j$ as extension degrees. The small-vertex construction of Theorem~\ref{detthm} represents this condition with only $O(j)$ vertices when the required intermediate determinant conditions are allowed. Thus the two types for a single form do not bound the possible extension periods of the wider diagram problem. This example uses only linear arrows. A common zero quadratic may be adjoined without changing the comparison set.

\section{Checks and limits}
\subsection{Finite comparisons}
We give replication details for two small checks. They test the encoding and the reconstruction step independently of the algorithms for radical and semisimple algebras.

In dimension two over the binary field there are eight forms and six invertible variable changes. For each of the $8^2\cdot6=384$ triples $(F,G,a)$ take upper triangular representatives $B,C$. Loop over all 16 binary matrices $T$ and test all four entries of
\[
                  T^\trp a+a^\trp T=B+a^\trp C a .
\]
Independently test $F(x)=G(ax)$ on the four points. The 48 positive triples each give eight lifts. Each of the other 336 gives none.

For three variables over $\F_2$ encode a quadratic by its eight values in binary lexicographic order. The six monomial vectors are independent and give a space of 64 words. Starting with the zero subspace, enlarge each current subspace $S$ by forming $S\cup(v+S)$ for each $v$ outside it and discarding duplicate spaces. This gives 2,825 subspaces. For each, store the subset $T$ of points killed by the zero-polar words together with the list of polar matrices and restricted words. Each polar matrix occurs once in the list after identifying equal pairs. These records distinguish all the spaces.

For each space and each of the 168 invertible substitutions, compute the transformed record using the inverse image of $T$ and one pulled-back representative per polar. Compare the space indexed by this record against direct pullback of every word. We obtained agreement for all $474{,}600$ pairs. The table gives the sums of stabilizer orders and the orbit counts obtained by dividing each sum by 168.
\begin{center}
\begin{tabular}{@{}r rr r@{}}
\toprule
Dimension&Spaces&Sum of orders&Orbits\\
\midrule
0&1&168&1\\
1&63&672&4\\
2&651&2520&15\\
3&1395&4704&28\\
4&651&2520&15\\
5&63&672&4\\
6&1&168&1\\
\bottomrule
\end{tabular}
\end{center}
The symmetry in this table is consistent with the fact that a matrix and its transpose have identical invariant-subspace counts in each dimension, by similarity. Annihilators relate complementary dimensions for the dual action. These computations check small consequences. They do not implement the full algorithm of Theorem~\ref{liftmain}.

\subsection{Exhaustive tests of two intermediate counts}
We also tested the two-quotient calculation in the smallest case with a nontrivial shear on each side. Take $X=V=\F_2^2$ with the first coordinate line as each distinguished subspace. Prescribe the identity on both quotients. Each object consists of two binary forms
\[
 \begin{aligned}
   F(x,y)&=R x^2+Pxy+My^2,\\
   G(x,y)&=D x^2+Cxy+Hy^2 .
 \end{aligned}
\]
There are 64 objects and $4{,}096$ ordered pairs. Write the target coefficients as $r,a,m,d,c,h$ in the same order. The only possible changes are the label and variable shears $p,t\in\F_2$. The leading comparison requires $R=r,P=a$. For each passing pair we counted shears through the middle by
\[
                M=m+(a+r)t,\quad D=d+pr,\quad C=c+pa,
\]
then imposed the last condition
\[
                 H=h+(c+d)t+p\big(m+(a+r)t\big).
\]
Independently, form the two polynomials obtained by pulling back $F'$ and $G'+pF'$ along $(x,y)\mapsto(x+ty,y)$ and test all four binary points. The two sets of successful shears agreed in every case. The table records the number of ordered pairs with each intermediate and final count.
\begin{center}
\begin{tabular}{@{}r rrrr@{}}
\toprule
Through middle & Final 0 & Final 1 & Final 2 & Final 4\\
\midrule
0 & 3744 & 0 & 0 & 0\\
1 & 128 & 128 & 0 & 0\\
2 & 16 & 32 & 16 & 0\\
4 & 4 & 0 & 24 & 4\\
\bottomrule
\end{tabular}
\end{center}
The final counts sum with multiplicity to $256=64\cdot4$, as each source and shear pair determines one target. The zero column shows that even four possible middle solutions need not yield a single full comparison. Whenever the final count is positive it is either the middle count or half of it, as predicted by the one-dimensional binary displacement.

For a second test compute the polar radical of each of the 64 ternary binary forms directly from the addition table of $\F_2^3$. Enumerating the 168 substitutions gives the following groups of forms, with the orders predicted by Proposition~\ref{singlecounts}.
\begin{center}
\begin{tabular}{@{}r lrr@{}}
\toprule
$r$ & Restriction to $R$ & Order & Forms\\
\midrule
1 & nonzero & 6 & 28\\
1 & zero, split quotient & 8 & 21\\
1 & zero, other quotient & 24 & 7\\
3 & nonzero & 24 & 7\\
3 & zero & 168 & 1\\
\bottomrule
\end{tabular}
\end{center}
For example the second and third rows account for the split and anisotropic planes after taking a one-dimensional radical. The four nonzero rows give the four orbits of lines in the earlier table, since over $\F_2$ a line has one nonzero generator. Finally enumeration in $\F_4[t]/(t^3)$ with the involution of Section~\ref{count} gave eight solutions each for $\lambda=0,1$ and none for the other two values. The computation used $\F_4=\F_2[z]/(z^2+z+1)$ and all sixteen possible pairs of coefficients above the constant one.

\subsection{Scope of the complexity claim}
The polynomial bound is in the dense dimensions. For example, the direct encoding already introduces $m$ unconstrained square matrices and the regular representation can enlarge the instance substantially. No near-linear implementation bound follows. We also do not obtain a polynomial algorithm for unrestricted quadratic-space comparisons from enumeration when both branch dimensions are large. The vanishing proved for~\eqref{phi} solves a residual lifting issue for an ordered comparison. It supplies no list of label isomorphisms for an unordered one.

Two questions remain useful. Can one compute the interacting residue and radical tests without storing a regular representation of the full endomorphism algebra? Can one choose polar comparisons up to the action on the restriction map $R_U$ with a smaller search than all of $\GL_r(k)$? The identity~\eqref{recon} specifies the information that must be kept in any such reduction.

\subsection*{Provenance}
David Ganz requested this project and its integration with earlier work. The manuscript was developed with OpenAI Codex. It incorporates public arguments from the MathProofs collection and gives the relevant proofs here, with the explicit external algebra and integer algorithms cited above. The checks were performed using Python. No independent human verification of the entire argument is asserted.

\end{document}